\documentclass[11pt,a4paper]{article}
\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage[hidelinks,pdfauthor={Sai Vemprala},pdftitle={Finite flat universes always begin at an edge of spacetime}]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\Mt}{\widetilde{M}}
\newcommand{\gt}{\tilde{g}}
\newcommand{\cP}{\mathcal{P}}

\newcommand{\cH}{\mathcal{H}}
\newcommand{\tm}{t_-}
\newcommand{\tpl}{t_+}
\DeclareMathOperator{\dive}{div}
\DeclareMathOperator{\vol}{vol}
\title{Finite flat universes always begin at an edge of spacetime}
\author{Sai Vemprala}
\date{Version 2, January 2027}

\begin{document}
\maketitle

\begin{abstract}
Every finite flat universe begins at an edge, past which no continuous metric continues it. We prove this for every flat FLRW universe with $n\ge2$ space dimensions that expands from zero size, if the pressure $p$ is at most a fixed multiple of the density $\rho$. If also $p\ge-\rho$, we decide every flat space, finite or infinite: continuation to the past is possible exactly when the expansion rate is bounded and the fundamental group is trivial or infinite cyclic. So inflation can remove the edge only if at most one direction of space is closed.

Expansion need not be even for this. Let space have the topology of a flat manifold with two closed directions, and let light have travelled infinitely far since the beginning. If the light cones stay within fixed bounds and their variation across space is integrable in conformal time, the universe begins at an edge. Nothing is assumed about the local expansion, the matter or the field equations. We also extend the classification to uneven universes close to exponential expansion, and we find an edge for uneven Big Bangs whose light cones never settle.

For any number of homogeneous scalar fields with an interaction potential bounded below, almost every expanding state begins at an edge at a finite time, and $p/\rho$ tends to $1$ on average towards it.

The proofs are geometric. If the universe could be continued, one small chart would contain some event twice, or one slice measured in two ways would give a finite and an infinite answer, or five events near one light ray would not fit together.

The uneven universes here are given metrics, not solutions found from initial data. Gravitational waves of fixed wavelength on an exponentially expanding background grow towards the past and are not covered. AI systems found the proofs. No human expert has read them. The classification for $-\rho\le p\le\rho$ is machine-checked in Lean.
\end{abstract}

\section{Introduction}

\subsection{The result}

Going back in time, a flat expanding universe with metric $-\dd t^2+a(t)^2|\dd x|^2$ shrinks without limit if $a\to0$. This can happen at a finite time, as in a radiation-filled universe, or only as $t\to-\infty$, as in exponential expansion with $a=e^{t}$. The second case can be incomplete too: by the theorem of Borde, Guth and Vilenkin \cite{BGV}, a null or noncomoving timelike geodesic is incomplete to the past if the average expansion rate along it stays above a positive constant. Incompleteness does not say whether the spacetime stops there. The flat slicing of de Sitter space, $a=e^{t}$, is part of a larger smooth spacetime, and the boundary is only the edge of a coordinate system. For flat universes we decide which of the two happens.

\begin{definition}\label{def:ext}
Let $M$ be a smooth connected Hausdorff manifold with a Lorentzian metric $g$ of class at least $C^2$. A \emph{$C^0$-extension} of $(M,g)$ is a smooth isometric embedding $\iota:M\to\Mt$ into a smooth Hausdorff manifold $\Mt$ of the same dimension with a continuous Lorentzian metric $\gt$, such that the topological boundary $\partial\iota(M)$ of the image is not empty. If there is none, $(M,g)$ is \emph{$C^0$-inextendible}.

Let $(M,g)$ be time-oriented. A \emph{past witness} is a smooth curve $\sigma:[0,1]\to\Mt$ that is timelike at every parameter including $0$ and $1$, with $\sigma(0)\in\partial\iota(M)$ and $\sigma((0,1])\subset\iota(M)$, such that $\iota^{-1}\circ\sigma$ is future directed on $(0,1]$. If some $C^0$-extension has a past witness we say that $(M,g)$ \emph{can be continued to the past}. If none has one, we say that $(M,g)$ \emph{begins at an edge}. By this convention a spacetime in which no past directed timelike curve ends, such as Minkowski space, also begins at an edge. The flat universes below have $a\to0$.
\end{definition}

Nothing else is assumed about $(\Mt,\gt)$: no time orientation, no causality condition, no second countability, no differentiability of $\gt$ and no field equation. A \emph{future witness} is a past witness for the opposite time orientation of $M$.

Let $n\ge2$ and let $N$ be a complete connected flat Riemannian manifold of dimension $n$, with metric $|\dd x|^2$. So $N=\R^n/\Gamma$ with a discrete group $\Gamma$ of isometries that acts freely. Space is \emph{finite} if $N$ is compact, for instance a flat torus. Let $a:(\tm,\tpl)\to(0,\infty)$ be a $C^2$ function with $-\infty\le\tm<\tpl\le\infty$, and $H=a'/a$. We call
\begin{equation}\label{eq:flatuniverse}
M=(\tm,\tpl)\times N,\qquad g=-\dd t^2+a(t)^2|\dd x|^2,
\end{equation}
time-oriented by $\partial_t$, a \emph{flat universe} if $a(t)\to0$ as $t\to\tm$ and, for some $t_0\in(\tm,\tpl)$ and some constant $k$,
\begin{equation}\label{eq:energy}
H>0\qquad\text{and}\qquad -kH^2\le H'\le0\qquad\text{on }(\tm,t_0).
\end{equation}

\begin{theorem}\label{thm:main}
A flat universe with space $N=\R^n/\Gamma$ can be continued to the past if and only if $H$ is bounded on $(\tm,t_0)$ and $\Gamma$ is trivial or infinite cyclic. In particular:
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item every flat universe with compact $N$ begins at an edge;
\item a flat universe with $N=\R^n$ begins at an edge if and only if $H$ is unbounded on $(\tm,t_0)$.
\end{enumerate}
\end{theorem}

The group $\Gamma$ is the fundamental group of $N$. It is infinite cyclic for $N=S^1\times\R^{n-1}$, and never for compact $N$, since $n\ge2$. For finite space the condition $H'\le0$ is not needed.

\begin{theorem}\label{thm:lower}
Let $M$ and $g$ be as in \eqref{eq:flatuniverse}, with $a\to0$ as $t\to\tm$ and with $H>0$ and $H'\ge-kH^2$ on $(\tm,t_0)$ for a constant $k$. If $\Gamma$ contains two linearly independent translations, for instance if $N$ is compact, then $M$ begins at an edge. For $n\le3$ every $\Gamma$ that is neither trivial nor infinite cyclic contains two such translations.
\end{theorem}

The Einstein equations with units $8\pi G=1$ give
\[
\rho=\tfrac{n(n-1)}2H^2,\qquad \rho+p=-(n-1)H',\qquad \rho-p=(n-1)(H'+nH^2)
\]
for the density and the pressure, where a cosmological constant is counted as part of $\rho$ and $p$. So \eqref{eq:energy} says that the universe expands and
\[
-\rho\le p\le C\rho\qquad\text{with a finite constant }C,\qquad k=\tfrac n2(1+C).
\]
The value of $C$ does not matter. The condition $p\le\rho$ of ordinary matter is the case $C=1$. Theorem~\ref{thm:lower} needs only $p\le C\rho$, so the pressure may be as negative as one likes. For $N=\R^n$ the theorem says that \emph{the universe begins at an edge exactly when the density is unbounded towards the past}. Dust, radiation, stiff matter, a cosmological constant $\Lambda>0$ and all mixtures of them with nonnegative densities are included, and so is any history in which $p/\rho$ keeps changing between $-1$ and a finite bound. Nothing is assumed about how slowly $H$ diverges. It may grow like $\log\log(1/a)$, and $H'/H^2$ may oscillate forever.

If $H$ is bounded then $\tm=-\infty$, and for $N=\R^n$ the boundary of the extension that we construct is null. Closing up space in more than one direction destroys every continuation to the past, for a simple reason. Consider the events that lie between an early point and a fixed later point of a curve that enters from an extension. At an intermediate time they fill a lens in $\R^n$. Its thickness is bounded below, and its width tends to infinity as the early point moves back. The whole lens comes from one small chart of the extension, so no two of its points are the same event of $M$. If $\Gamma$ contains two independent translations, one of their combinations is almost parallel to the lens and moves a point of the lens to another one. These two are the same event, a contradiction. In general $\Gamma$ may combine translations with rotations. Then we use the lenses of all curves that enter near the given one, and compare volumes. If $\Gamma$ is infinite cyclic such a collision need not happen, and there are continuations.

The flat slicing of de Sitter space with the identifications of a torus is the simplest example for (a). Here $a=e^t$, and the spacetime is locally isometric to de Sitter space, so its curvature is constant. Numasawa and Yoshida \cite{NuY} study this spacetime. We discuss their extension in Section~\ref{sec:earlier}.

\subsection{Scalar fields and inflation}

Let $n\ge2$, $m\ge1$, and let $V:\R^m\to\R$ be a $C^2$ function with
\begin{equation}\label{eq:Vlow}
V(\phi)\ge-c\,(1+|\phi|)^q\qquad\text{for constants }c\ge0,\ 0\le q<2 .
\end{equation}
This holds if $V$ is bounded below. Homogeneous scalar fields $\phi=(\phi_1,\dots,\phi_m)(t)$ that interact through the potential $V$ in a universe of the form \eqref{eq:flatuniverse} satisfy
\begin{equation}\label{eq:sf}
\phi''+nH\phi'+\nabla V(\phi)=0,\qquad \tfrac{n(n-1)}2H^2=\tfrac12|\phi'|^2+V(\phi),\qquad H>0 .
\end{equation}
The density is $\rho=\frac12|\phi'|^2+V$ and the pressure is $p=\frac12|\phi'|^2-V$. The state $(\phi,\phi')$ at one time lies in the open set $\cP=\{(\phi,v)\in\R^{2m}:\frac12|v|^2+V(\phi)>0\}$ and determines the solution on a maximal interval $(\tm,\tpl)\ni0$ on which the state stays in $\cP$. We put $a(0)=1$ and let $M_{\phi_0,v_0}=(\tm,\tpl)\times N$ be the universe with initial state $(\phi_0,v_0)$.

\begin{theorem}\label{thm:sf}
Let $V\in C^2(\R^m)$ satisfy \eqref{eq:Vlow}.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item If $\Gamma$ is neither trivial nor infinite cyclic, in particular if $N$ is compact, then $M_{\phi_0,v_0}$ begins at an edge for every $(\phi_0,v_0)\in\cP$.
\item If $\Gamma$ is trivial or infinite cyclic, for instance $N=\R^n$, then $M_{\phi_0,v_0}$ can be continued to the past if and only if $H$ is bounded on $(\tm,0]$. The set of these states has Lebesgue measure zero.
\item For almost every $(\phi_0,v_0)\in\cP$ the beginning is at a finite time, $\tm>-\infty$, and $\int_{\tm}^0\dd t/a<\infty$. Moreover $a(t)=(t-\tm)^{1/n+o(1)}$ as $t\to\tm$, and the mean of $p/\rho$ with respect to $\log a$ over the interval from $t$ to $0$ tends to $1$.
\item If $V\ge0$, then every $M_{\phi_0,v_0}$ that begins at an edge has no $C^0$-extension at all.
\end{enumerate}
\end{theorem}

So almost every solution begins like a universe filled with stiff matter, $p=\rho$. There is no condition on how fast $V$ grows upwards, and $V$ may be a plateau of the kind used for inflation. The proof rests on one identity. If one follows the solutions into the past and measures time by $\log(1/a)$, the volume of a set of states in $\R^{2m}$ grows exactly like $a^{-nm}$, whatever the potential is. The exceptional set in (b) is invariant under the evolution, so the choice of the initial time does not matter. It need not be empty.

\begin{remark}[An exception]\label{rem:exception}
Let $n=3$, $m=1$, $h(\phi)=2+\tanh\phi$ and $V=3h^2-2(h')^2$. Since $h\ge1$ and $0<h'\le1$, $V\ge1$. If $\phi'=-2h'(\phi)$, then $H=h(\phi)$ solves \eqref{eq:sf}. Going back in time, $\phi\to\infty$ and $H\to3$. So for $N=\R^3$ this universe can be continued to the past. By Theorem~\ref{thm:sf} almost every state near one of its states leads, for the same potential, to a universe that begins at an edge.
\end{remark}

\subsection{Uneven universes}

The universes above expand in the same way everywhere and in all directions. The next results do not assume this. Let $N$ be a connected $n$-manifold, $n\ge2$, of one of two kinds. Either $N=\R^n/\Gamma$ with the flat background metric $|\dd x|^2$, or $N$ is compact with an arbitrary smooth Riemannian background metric. An \emph{uneven universe} is a spacetime
\begin{equation}\label{eq:uneven}
M=(u_-,u_+)\times N,\qquad g=\Omega(u,x)^2\big(-\dd u^2+Q_u\big),
\end{equation}
time-oriented by $\partial_u$, with a function $\Omega>0$ and a family of Riemannian metrics $Q_u$ on $N$ such that $g$ is of class $C^2$ and the slices $u=\text{const}$ are Cauchy hypersurfaces, which is automatic if $N$ is compact. We assume that, for $u$ near $u_-$, all the $Q_u$ lie between two fixed positive multiples of the background metric. So $u$ is a conformal time, the metrics $Q_u$ describe the light cones, and $\Omega$ is the local size of the universe. The flat universe \eqref{eq:flatuniverse} has $Q_u=|\dd x|^2$ and $\Omega=a$. Let $L(u)$ and $L_2(u)$ be continuous functions that bound the first and the second covariant derivative of $Q_u$ on $N$ with respect to the background metric.

\begin{theorem}[Two closed directions]\label{thm:two}
Let $N=\R^n/\Gamma$, where $\Gamma$ contains two linearly independent translations, for instance with $N$ compact. If $u_-=-\infty$ and
\[
\int_{-\infty}L(u)\,\dd u<\infty ,
\]
then the uneven universe $M$ begins at an edge.
\end{theorem}

There is no condition on $\Omega$, no energy condition and no field equation. The metrics $Q_u$ may be far from isotropic, and their axes may keep turning. Nothing has to converge. If $Q_u$ does not depend on $x$ the condition on $L$ is empty. By the convention in Definition~\ref{def:ext} the theorem includes cases without a beginning, such as $\Omega=1$ on a torus. Its content lies in the cases where past directed curves end.

\begin{corollary}\label{cor:ratios}
Let $a_1,\dots,a_n$ be positive $C^2$ functions on $(\tm,\tpl)$ whose quotients $a_i/a_j$ are bounded near $\tm$, with $\int_{\tm}\dd t/a_1=\infty$, and let $\Gamma$ be a discrete group of translations of rank at least two. Then $(\tm,\tpl)\times\R^n/\Gamma$ with $g=-\dd t^2+\sum_ia_i(t)^2(\dd x^i)^2$ begins at an edge.
\end{corollary}

Here and below $\int_{\tm}$ means the integral over $(\tm,t_0)$ for some, hence every, $t_0$, and similarly for $\int_{-\infty}$ and $\int_{u_-}$.

\begin{remark}[The light cones have to stay within bounds]\label{rem:misner}
For $n\ge2$ and $t>0$ consider $g=-\dd t^2+t^2(\dd x^1)^2+(\dd x^2)^2+\dots+(\dd x^n)^2$ on a torus. All directions are closed, the volume tends to zero as $t\to0$, and $\int\dd t/t=\infty$. But with $T=t^2$ and $x'=x^1+\frac12\log T$ the first two terms become $T(\dd x')^2-\dd x'\dd T$, which is a smooth Lorentzian metric also for $T\le0$. So this spacetime, a product of Misner space and a flat torus, can be continued to the past. Here $a_2/a_1=1/t$ is unbounded, so this condition cannot be dropped in Corollary~\ref{cor:ratios}, nor the corresponding bounds on $Q_u$ in Theorem~\ref{thm:two}.
\end{remark}

The second result extends Theorem~\ref{thm:main} to uneven universes that are close to exponential expansion. For $u_-=-\infty$ put $D=-u$. On $\R^n/\Gamma$ we write $Q_u$ as a symmetric matrix and $I$ for the identity.

\begin{theorem}[Near exponential expansion]\label{thm:near}
Let $N=\R^n/\Gamma$ and $u_-=-\infty$.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item Suppose that there is a continuous function $\varepsilon(u)$ with
\begin{equation}\label{eq:near}
\sup_{x}\big(\|Q_u^{1/2}-I\|+\|Q_u^{-1/2}-I\|+\|\partial_xQ_u\|\big)\le\varepsilon(u),\qquad\int_{-\infty}\varepsilon(u)\,\dd u<\infty .
\end{equation}
If $\sup_xD\,\Omega\to0$ as $u\to-\infty$, then $M$ begins at an edge, for every $\Gamma$. If $D\,\Omega$ is bounded near the past end and $\Gamma$ is neither trivial nor infinite cyclic, then $M$ begins at an edge.
\item If $D\,\Omega\to\kappa\in(0,\infty)$ and $D^2\|Q_u-I\|\to0$ as $u\to-\infty$, both uniformly in $x$, and $\Gamma$ is trivial or infinite cyclic, then $M$ can be continued to the past.
\end{enumerate}
\end{theorem}

So if \eqref{eq:near} holds, $D\,\Omega\to\kappa\in[0,\infty)$ and $D^2\|Q_u-I\|\to0$, both uniformly, then $M$ can be continued to the past if and only if $\kappa>0$ and $\Gamma$ is trivial or infinite cyclic. An example with light cones that vary from place to place is
\[
Q_u=I+D^{-3}\sin(D)\,S(x),\qquad\Omega=\frac1D\Big(1+\frac{\cos(D)}D\,f(x)\Big)
\]
for large $D$, with a bounded smooth function $f$ and a smooth symmetric matrix function $S$ that is bounded with its first derivatives, both compatible with $\Gamma$.

\begin{theorem}[Finite conformal time]\label{thm:finite}
Let $u_->-\infty$, and suppose that
\begin{gather}
\int_{u_-}\Big(L+(u-u_-)(L_2+L^2)\Big)\dd u<\infty ,\label{eq:LM}\\
\Omega(u,x)\le\mathsf F(u)\quad\text{for a continuous function $\mathsf F>0$ with}\quad\int_{u_-}\mathsf F(u)^{1-n}\,\dd u=\infty .\label{eq:F}
\end{gather}
Then the uneven universe $M$ begins at an edge.
\end{theorem}

Condition \eqref{eq:LM} holds if the first two derivatives of $Q_u$ along $N$ are bounded. Nothing is assumed about derivatives of $Q_u$ in $u$, and $Q_u$ need not converge. An example is $Q_u=I+\epsilon\sin(1/u)S(x)$ with $u_-=0$, small $\epsilon$ and a smooth symmetric matrix function $S$ on $\R^n/\Gamma$ that is bounded with its first two derivatives. If $\Omega=Ba$ with a bounded function $B$ and a scale factor $a$ with $\dd t=a\,\dd u$, then \eqref{eq:F} follows from $\int_{\tm}\dd t/a^n=\infty$.

Finally, the classification of Theorem~\ref{thm:main} does not change if a flat universe is stretched by different amounts in different places, as long as the stretching converges towards the past, and becomes uniform there if light has travelled infinitely far.

\begin{corollary}[Uneven stretching]\label{cor:stretch}
Let $(M,g)$ be a flat universe in the sense of \eqref{eq:energy} and let $w$ be a positive $C^2$ function on $M$. If $\int_{\tm}\dd t/a<\infty$, suppose that $w$ converges, locally uniformly, to a positive continuous function on $N$ as $t\to\tm$. If $\int_{\tm}\dd t/a=\infty$, suppose that $w$ converges uniformly to a positive constant. Then $(M,w^2g)$ can be continued to the past if and only if $H$ is bounded on $(\tm,t_0)$ and $\Gamma$ is trivial or infinite cyclic.
\end{corollary}

If $\Gamma$ contains two linearly independent translations and $\int_{\tm}\dd t/a=\infty$, no condition on $w$ is needed, by Theorem~\ref{thm:two}.

\subsection{A criterion without symmetry}

Timelike and causal curves are piecewise $C^1$, with one-sided tangents that all have the same time direction. We say that \emph{timelike curves can be deformed} in a spacetime if for any two future directed timelike curves with the same end points, suitably parametrised by $[0,1]$, there is a continuous map $(\lambda,u)\mapsto c_\lambda(u)$ on $[0,1]^2$ such that every $c_\lambda$ is a future directed timelike curve with these end points and $c_0$, $c_1$ are the given curves. A causal curve is \emph{inextendible} if it has no end point in the spacetime, neither to the past nor to the future. A Cauchy hypersurface is met exactly once by every inextendible causal curve. For a function $\tau$ with timelike gradient, the \emph{flux} through a part $A$ of a level set is $\int_A\sqrt{-g(\nabla\tau,\nabla\tau)}\,\dd\sigma$, where $\dd\sigma$ is the induced volume.

\begin{theorem}\label{thm:harm}
Let $(M,g)$ be a time-oriented spacetime of dimension $n+1\ge3$ with a $C^2$ metric. Let $\tau:M\to\R$ be a $C^2$ function with timelike gradient that increases to the future, with $\inf\tau=-\infty$, all of whose level sets are Cauchy hypersurfaces. Let $\hat M\to M$ be a connected covering, for instance $\hat M=M$, with the lifted metric and the lifted function $\tau$. Assume:
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $\Box\tau\le0$ on $\{\tau<\tau_0\}$ for some $\tau_0$;
\item timelike curves can be deformed in $\hat M$;
\item for every compact $K\subset\hat M$ there is $\tau_1<\tau_0$ in the range of $\tau$ such that the integral curves of $\nabla\tau$ through $J^-(K)\cap\{\tau<\tau_1\}\subset\hat M$ meet $\{\tau=\tau_1\}\subset\hat M$ in a set of finite flux.
\end{enumerate}
Then $(M,g)$ begins at an edge.
\end{theorem}

If $\Box\tau=0$, then $\tau$ is a massless test field. Condition (iii) holds if the level sets in $\hat M$ are compact, or if the integral curves of $\nabla\tau$ that meet the past of a compact set all cross a relatively compact part of one level set. Conditions (ii) and (iii) cannot be dropped, see Section~\ref{sec:remarks}.

\begin{corollary}\label{cor:bianchi}
Let $n\ge2$, let $a_1,\dots,a_n$ be positive $C^2$ functions on $(\tm,\tpl)$ and $N=\R^n/\Gamma$ with a discrete group $\Gamma$ of translations, possibly trivial. If
\begin{equation}\label{eq:two}
\int_{\tm}\frac{\dd t}{a_i}<\infty\quad(i=1,\dots,n)\qquad\text{and}\qquad\int_{\tm}\frac{\dd t}{a_1a_2\cdots a_n}=\infty,
\end{equation}
then $(\tm,\tpl)\times N$ with $g=-\dd t^2+\sum_ia_i(t)^2(\dd x^i)^2$ begins at an edge.
\end{corollary}

Neither monotonicity nor a limit of the $a_i$ is assumed. For the Kasner metrics, $a_i=t^{p_i}$ with $\sum p_i=\sum p_i^2=1$, the second integral is $\int\dd t/t=\infty$. The first ones are finite if all $p_i<1$, which fails only for the flat metrics, whose exponents are $(1,0,\dots,0)$ up to order. The second condition is automatic if the metric solves the Einstein equations with a fluid at rest and $p\le\rho$ and $a_1\cdots a_n\to0$ (Remark~\ref{rem:fluid}).

\subsection{How the proof works}

Suppose there is a past witness, a curve that enters the universe from a continuous extension. In a small chart at its starting point the metric is almost that of Minkowski space. The region $W$ that can be reached downwards from the top of the chart without leaving the universe is the part above a Lipschitz graph. Take a slightly tilted spacelike plane that crosses this graph. The part $\Sigma$ of the plane in $W$ ends at the graph, where $\tau\to-\infty$. We lift $W$ and $\Sigma$ to the covering $\hat M$.

\emph{Below.} For every very negative $s$, the level set $\{\tau=s\}$ separates a fixed ball in $\Sigma$ from the graph. So its $(n-1)$-dimensional area is at least a constant $\beta>0$.

\emph{Above.} No two points of $\Sigma$ are timelike related in $\hat M$. This is where deformation of curves is used. So every integral curve of $\nabla\tau$ meets $\Sigma$ at most once, and the flux of $\nabla\tau$ through the part $\tau<\tau_1$ of $\Sigma$ is at most the flux that the same flow lines carry through the slice $\tau=\tau_1$. This is finite, and by the coarea formula it bounds the integral of the areas over $s<\tau_1$.

The two statements contradict each other, because $s$ ranges over an infinite interval. In a flat universe $\tau=-\int_t^{t_0}\dd s/a^n$ satisfies $\Box\tau=0$, and $p\le\rho$ gives $\tau\to-\infty$ if $H$ is unbounded. The flux is finite if $\int\dd t/a<\infty$. For an uneven universe with finite conformal time we use a function $\tau$ of $u$ only and bound the flux through $\Sigma$ directly. There the main step is to deform timelike curves into each other although the light cones vary from place to place. Interpolation between two curves fails by a small amount, which we repair by slowing the curves down where they differ.

\emph{Five events.} If $p>\rho$ is allowed, $\tau$ may stay bounded and the flux says nothing. We then look at two events on the entering curve that are close to the beginning, the later one at a time at which $1/(aH)$ is larger than ever before, and at events near one light ray between them. If there is a continuous extension, the squared time separations of these events are to leading order those of Minkowski space. Comparing three events on the ray with two events next to it shows that $1/a$ would be an affine function of conformal time there, as in de Sitter space. The bound on $p/\rho$ excludes this.

If $\int\dd t/a=\infty$, light has travelled infinitely far since the beginning, and the flux argument fails. We then argue in two other ways. If $H$ is unbounded, we use the function $D+4|x|$ with $D=\int_t^{t_0}\dd s/a$. Its high level sets on $\Sigma$ are graphs over parts of the sphere of directions $x/|x|$, with area at most a constant times the largest value of $(aD)^{n-1}$ on them, and $aD\to0$. If $H$ is bounded and $\Gamma$ is neither trivial nor infinite cyclic, we use the lenses described after Theorem~\ref{thm:main}.

For uneven universes there is no simple description of the lenses, and we do not know whether all timelike curves can be deformed into each other. In the proof of Theorem~\ref{thm:two} we construct two curves that start at an early point of the entering curve, pass through two copies of one event and return to the entering curve, and we deform each of them into the entering curve. At every time the velocities allowed by the light cone contain a ball of fixed size near the velocity of the entering curve. Steering with velocities in these balls for a long time reaches two copies of one event.

These arguments use no curvature and no geodesic equation.

\subsection{Earlier work}\label{sec:earlier}

\emph{Continuation.} For smooth flat universes with $N=\R^n$, Ling \cite[Remark~5 and Section~2.1]{L} and, in $3+1$ dimensions, Geshnizjani, Ling and Quintin \cite[Theorem~3.5]{GLQ} construct a continuous extension if $H$ has a positive limit as $t\to-\infty$. Theorem~\ref{thm:main} adapts this to $C^2$ scale factors and to one closed direction. Ferreira, Pinto-Neto and Xavier \cite[Theorem~1]{FPX} characterise $C^2$ extensions of this kind by limits of $H$ and $H'/a^2$. Yoshida and Quintin \cite{YQ} and, also for different scale factors along the axes, Nomura and Yoshida \cite{NY} study extensions through the behaviour of the curvature in parallel frames. When \cite{YQ} calls a spacetime continuously inextendible, this refers to continuous curvature, which is a stronger requirement on the extension than ours.

\emph{Finite space.} Sbierski \cite[Theorem~1.5]{S23} proves that universes whose slices are round spheres of dimension at least two and that have a Big Bang at finite time begin at an edge if $\int\dd t/a=\infty$, without further conditions on the scale factor. Proposition~\ref{prop:three}(d) is the counterpart for finite flat space, also without conditions on $a$. Spherical space is simply connected, while here we have to lift curves to the covering space. Numasawa and Yoshida \cite{NuY} study the torus version of the flat slicing of de Sitter space, show that incomplete null geodesics can be extended locally, and describe an extension of the section $x^2=\dots=x^n=0$ that contains a closed null curve and has quasi-regular singularities. They use the coordinates $\lambda=e^t$ and $v=x^1-1/\lambda$, in which the full metric is
\[
g=-2\,\dd\lambda\,\dd v+\lambda^2\dd v^2+\lambda^2\sum_{i\ge2}(\dd x^i)^2 .
\]
For $n\ge2$ this form degenerates at $\lambda=0$ in the directions $x^2,\dots,x^n$. So it extends the two-dimensional section, but it is not a $C^0$-extension of the whole spacetime. By Theorem~\ref{thm:sf}(a) and (d), with a constant potential and $\phi'=0$, there is none. They note that their analysis uses the periodicity of one direction only. If only one direction is closed there are indeed extensions, by Theorem~\ref{thm:main}. For de Sitter space with compact hyperbolic slices see Ishibashi, Koike, Siino and Kojima \cite{IKSK}.

\emph{Edges in infinite space.} Graf and van den Beld-Serrano \cite[Section~2.2]{GB} point out that for flat FLRW spacetimes with a Big Bang at finite time there was no general result that imposes conditions on the scale factor only. Without particle horizons Ling \cite[Theorem~1.1]{L} excludes continuation for smooth $a$, $N=\R^n$ and $\tm=-\infty$ if $aD\to\infty$, which for nonincreasing positive $H$ cannot happen. If $\int\dd t/a<\infty$, Sbierski \cite[Theorem~1.1]{S20} excludes locally Lipschitz extensions for a large class in $3+1$ dimensions. Sbierski \cite[Theorem~1.6]{S23} treats hyperbolic slices. For $a=t^p$ with $0<p<1$ see \cite{P1}, \cite{P2} and, with exact exponents and a Lean proof, the public repository \cite{CC}. Gunara \cite[Proposition~5.1, Corollaries~5.5 and~5.6]{G} treats $3+1$ dimensions with exponents near $\frac13$, also for compact flat slices, and certain scalar-field models. Le \cite{Le1,Le2} excludes extensions at an end point of the conformal boundary under causality conditions on the extension, including $a\sim t^p$ with $p\ge1$. A public project \cite{Cyc} proves for $N=\R^3$ and $h>0$ that $a=e^{ht}P(t)$ with $P$ smooth, positive and periodic can be continued exactly when $P$ is constant. That class and the one of Theorem~\ref{thm:main} share only constant $H$. On a finite flat space no metric with $a=e^{ht}P(t)$ can be continued to the past, not even if $P$ is constant or if $a$ decreases in a part of each cycle, by Theorem~\ref{thm:two}. For Kasner metrics see Miethke \cite{Mi}, whose theorem covers all nonflat vacuum exponents on $\R^n$ for $n\ge3$, and \cite{P4}, \cite{CC}. Corollary~\ref{cor:bianchi} gives a short proof that there is an edge and needs no exact powers. The proof of Proposition~\ref{prop:five} adapts a method of the Lean proof in \cite{P1}.

\emph{Uneven universes.} Uneven Big Bangs are treated in \cite{P2,P3,KL}. In \cite{P2} the metrics $Q_u$ have a $C^2$ limit at $u=0$ and $\Omega$ is asymptotic to a positive power of $u$ times a function on $N$. All positive powers and all complete $N$ are allowed there. Theorem~\ref{thm:finite} needs no limit of $Q_u$ and only an upper bound for $\Omega$, but it needs the integral in \eqref{eq:F} to diverge. Geshnizjani, Ling and Quintin \cite{GLQ} also discuss continuous extensions of past-eternal inflationary spacetimes beyond homogeneity and isotropy, for a perfect fluid. We found no earlier result that excludes continuous extensions of uneven universes with infinite conformal past because space is closed in two directions.

\emph{Flux.} That the gradient flow of a harmonic time function conserves flux is used in \cite[file \texttt{feedback/FLAT\_KASNER.md}, Theorem~2]{CC} to exclude extensions whose Christoffel symbols are locally integrable, if the initial flux is finite and another integral diverges on a set of positive measure of chart lines. Here the extension is only continuous and the level sets are cut by a spacelike plane. Chru\'sciel and Klinger \cite{CK} exclude continuous extensions across compact boundaries for globally expanding singularities. The chart in Section~\ref{sec:chart} adapts constructions from \cite{S18}, \cite{GLS}, \cite{S23} and \cite{P1}.

\emph{Scalar fields.} Foster \cite{Fo} describes the past of flat scalar-field universes for potentials that are regular at infinity with restricted growth, and shows that for almost all of them the potential becomes negligible against the kinetic energy. Giamb\`o, Giannoni and Magli \cite{GGM} show for one field and a class of potentials that homogeneous collapse generically ends at a finite time. Theorem~\ref{thm:sf} treats any number of interacting fields and needs only the lower bound \eqref{eq:Vlow}. We do not use the earlier results. Measures on the phase plane are discussed in \cite{RC}. Our measure argument only compares volumes under the flow.

We found no earlier statement of Theorem~\ref{thm:main}, apart from the cases listed above, or of Theorems~\ref{thm:lower}, \ref{thm:sf}, \ref{thm:two}, \ref{thm:near}, \ref{thm:finite} and~\ref{thm:harm}.

\subsection{What is not proved}\label{sec:not}

The uneven universes of this paper are given metrics. We do not start from initial data and solve the Einstein equations, and we do not show that a small disturbance of a flat universe satisfies the hypotheses. In one important case it does not. Let $n\ge3$. On the exponentially expanding background $a=1/D$, the amplitude $h$ of a linear gravitational wave with wave number $\lambda>0$ satisfies $h_{uu}+(n-1)\frac{a_u}ah_u+\lambda^2h=0$. The solutions are $D^{n/2}$ times Bessel functions of order $n/2$ of $\lambda D$, so they grow like $D^{(n-1)/2}$ towards the past. On a finite flat space every nonzero superposition of such waves is therefore unbounded towards the past, since its Fourier coefficients are. So it violates the bounds on $Q_u$ in Theorem~\ref{thm:two}. This theorem covers universes that are uneven in their expansion, and light cones whose variation from place to place dies out towards the past at the stated rate. It does not show that the obstruction survives gravitational waves. Near a Big Bang at finite conformal time the situation is different: for radiation, $a=u$ and $n=3$, the wave $\sin(\lambda u)/u$ is compatible with the bounds and the wave $\cos(\lambda u)/u$ is not.

Theorems~\ref{thm:main} and~\ref{thm:sf} concern metrics that are exactly of the form \eqref{eq:flatuniverse}, and the sets of hypotheses of the other theorems cannot be combined freely. Theorem~\ref{thm:sf} uses Lebesgue measure on initial states. It is not a statement about the probability of our own universe. The extensions that we construct are continuous. Nothing is said about whether a physical law would select one of them, or what would lie beyond.

\subsection{This version}

Version 1 of this paper (1 January 2027) proved Theorem~\ref{thm:main} for $-\rho\le p\le\rho$, Theorem~\ref{thm:sf}(a), (b), (d) for one field and $V\ge0$, Theorem~\ref{thm:harm} and Corollary~\ref{cor:bianchi}. New in version 2 are the larger range of pressures, Theorem~\ref{thm:lower}, several fields and Theorem~\ref{thm:sf}(c), and all results on uneven universes.

AI systems found and wrote the proofs. Separate AI systems refereed them. No human expert has read them.

\subsection{The Lean check}\label{sec:lean}
The results of version 1 are machine-checked in Lean~4, against the statements as written in \texttt{Flat/Statement.lean} and \texttt{Flat/FluxStatement.lean}. The proofs use only the three standard axioms of Lean. The project and instructions are in \texttt{anc/}. In the numbering of this version, the checked statements are the following, for all $n\ge2$.
\begin{itemize}[nosep]
\item Theorem~\ref{thm:main} for $-\rho\le p\le\rho$, that is, for $k=n$, and for every flat space.
\item Proposition~\ref{prop:three}, all five parts, without any condition on the pressure. In particular the first statement of Theorem~\ref{thm:lower} is checked if $\int_{\tm}\dd t/a=\infty$.
\item Theorem~\ref{thm:harm} and Corollary~\ref{cor:bianchi}.
\item For one scalar field with $V\ge0$: the maximal solution exists and is unique. If $\Gamma$ is neither trivial nor infinite cyclic, or if $N$ is compact, there is no $C^0$-extension. In the other cases there is a set of states of measure zero such that the universe has no $C^0$-extension for all other states and can be continued to the past for the states in this set. Also $H$ is unbounded for almost every state.
\item The continuation in Remark~\ref{rem:exception}, Lemma~\ref{lem:future}, and the example $a=t$ with $n=1$ in Section~\ref{sec:remarks}.
\end{itemize}
Not checked are the results that are new in version 2: Proposition~\ref{prop:five}, and with it the case $p>\rho$ of Theorem~\ref{thm:main} and the case $\int_{\tm}\dd t/a<\infty$ of Theorem~\ref{thm:lower}; several fields, potentials with negative values and Theorem~\ref{thm:sf}(c); and all results on uneven universes.

Some of the Lean proofs differ from those printed here, as \texttt{METHOD.md} explains. So the check confirms the statements and not every printed step. Whether the Lean definitions express the definitions of this paper is a question of reading. One AI system wrote the statements before the proofs were begun, except those for Theorem~\ref{thm:harm}. Another one wrote these and all proofs. Each of them compared all statements with the paper.

\section{A chart where a curve enters}\label{sec:chart}

In this section $(M,g)$ is a connected time-oriented spacetime of dimension $n+1\ge3$ with a $C^2$ metric, and $\theta:M\to\R$ is a $C^1$ function with timelike gradient that increases to the future and whose level sets are Cauchy hypersurfaces. We write $\theta_-=\inf\theta\in[-\infty,\infty)$. This value is not attained. We write $p\ll q$ if there is a future directed timelike curve from $p$ to $q$. The level sets are spacelike, so $(M,g)$ is globally hyperbolic. For compact $K\subset M$, $s>\theta_-$ and $p\in M$ the sets
\begin{equation}\label{eq:compact}
J^-(K)\cap\{\theta\ge s\}\quad\text{and}\quad J^-(K)\cap J^+(p)
\end{equation}
are compact \cite[Chapter~14]{ON}. See \cite{CG,Mg} for metrics of low regularity.

Let $\varpi:\hat M\to M$ be a covering with $\hat M$ connected, for instance the identity. We give $\hat M$ the lifted metric, the lifted time orientation and the function $\theta\circ\varpi$, which we also call $\theta$. If the projection of a causal curve of $\hat M$ has an end point in $M$, then the curve has an end point in $\hat M$, because $\varpi$ is a covering. So the level sets of $\theta$ in $\hat M$ are Cauchy hypersurfaces too. Denote by $\cH^{n-1}$ the $(n-1)$-dimensional Hausdorff measure of $\R^n$.

\begin{proposition}\label{prop:slice}
Assume that timelike curves can be deformed in $\hat M$ and that some $C^0$-extension of $(M,g)$ has a past witness. Then there are a compact set $\hat T\subset\hat M$, a spacelike hypersurface $\Sigma\subset J^-(\hat T)$ of $\hat M$, a diffeomorphism $\Xi$ from $\Sigma$ onto an open set of $\R^n$, and $\beta>0$ with the following properties.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item There are no $p,q\in\Sigma$ with $p\ll q$ in $\hat M$.
\item $|\dd\Xi(v)|^2\le2\,g(v,v)$ for every $v$ tangent to $\Sigma$.
\item Let $f:\Sigma\to\R$ be continuous with $f(p_j)\to\infty$ for every sequence $p_j\in\Sigma$ with $\theta(p_j)\to\theta_-$. Then $\cH^{n-1}(\Xi(\{f=R\}))\ge\beta$ for all sufficiently large $R$.
\item There are points $A_s\in\hat M$, $0<s\le s_0$, and a constant $C$ with the following properties. If $s<s'$ then $A_s\ll A_{s'}$. As $s\to0$, $\theta(A_s)\to\theta_-$. For every $s<s_0$ the map $\varpi$ is injective on the set $\{p\in\hat M:A_s\ll p\ll A_{s_0}\}$, and every timelike curve in $\hat M$ from $A_s$ to $A_{s_0}$ has length at most $C$.
\item There is $s_1<s_0$ such that $p\ll A_{s_1}$ for every $p\in\Sigma$, and $\varpi$ is injective on the union of the sets $\{p'\in\hat M:p\ll p'\ll A_{s_0}\}$ with $p\in\Sigma$.
\end{enumerate}
\end{proposition}

\begin{proof}
We identify $M$ with the open set $\iota(M)\subset\Mt$. Let $\sigma$ be the past witness.

\medskip\noindent\emph{Step 1: the chart.} Since $\sigma$ is smooth with $\sigma'(0)\ne0$, there are smooth coordinates $(S,X)\in\R\times\R^n$ of $\Mt$ near $\sigma(0)=(0,0)$ in which $\sigma$ runs along the positive $S$-axis. After a linear change that preserves this axis, $\gt$ is the Minkowski metric $-\dd S^2+|\dd X|^2$ at the origin. By continuity, in a convex neighbourhood $Z_0$ of the origin the following holds for every tangent vector $v=(v^0,v')\neq0$.
\begin{itemize}[nosep]
\item If $2|v'|\le|v^0|$, then $v$ is timelike. If $v$ is causal, then $|v'|\le2|v^0|$. Always $-\gt(v,v)\le2|v^0|^2$.
\item If $v^0=\ell\cdot v'$ with $|\ell|\le\frac14$, then $\gt(v,v)\ge\frac12|v'|^2$.
\end{itemize}
We call a timelike curve in $Z_0$ \emph{rising} if $\dd S>0$ on its tangents.

Choose $b>0$ with $(s,0)\in Z_0\cap M$ for $0<s\le b$, and then $r>0$ such that the cylinder $[-b,b]\times\overline{B_r}$ lies in $Z_0$ and its top $T=\{b\}\times\overline{B_r}$ lies in $M$. Here $B_r\subset\R^n$ is the open ball about $0$. Let $Z=(-b,b)\times B_r$ and
\[
W=\{(S,X)\in Z:\ [S,b]\times\{X\}\subset M\}.
\]
$W$ is open, because $M$ is open and the segments are compact, and it contains $(s,0)$ for $0<s<b$. The vector field $\partial_S$ is timelike. It is future directed in $M$ on the axis, hence on the connected set $T$, hence along every segment in the definition of $W$. So on $W$ a future directed timelike curve of $M$ is the same as a rising one. Every point of $W$ lies in $J^-(T)$. There may be other points of $M$ in $Z$, below $W$. We do not use them.

The vertical segments give a homotopy in $M$ from the map $W\cup T\to T$, $(S,X)\mapsto(b,X)$, to the inclusion $W\cup T\to M$. Since $T$ is a ball, it lifts to $\hat M$, and by the homotopy lifting property the inclusion has a continuous lift
\[
\jmath:W\cup T\to\hat M,\qquad\varpi\circ\jmath=\mathrm{id}.
\]
So $\varpi$ is injective on $\jmath(W)$, and $\jmath$ is an isometry of $W$ onto an open subset of $\hat M$. Put $\hat T=\jmath(T)$. Then $\jmath(W)\subset J^-(\hat T)$.

\medskip\noindent\emph{Step 2: curves that start in $W$.} \emph{Let $c:[0,1]\to Z$ be a timelike curve with $c(0)\in W$. If $c$ is rising, or if $c$ is a future directed curve of $M$, then $c$ lies in $W$ and is rising.} Let $u_*$ be the supremum of the $u$ with $c([0,u])\subset W$. On $[0,u_*)$ the curve is both rising and future directed. For $u<u_*$ the vertical segment from $c(u)$ up to $T$ lies in $K=J^+(c(0))\cap J^-(T)$, which is compact in $M$ by \eqref{eq:compact} and therefore closed in $\Mt$. Every point of the vertical segment from $c(u_*)$ up to $T$ is a limit of points of these segments, so it lies in $K\subset M$. Hence $c(u_*)\in W$. As $W$ is open, $u_*=1$.

\medskip\noindent\emph{Step 3: the lower boundary of $W$ is a graph.} For $X\in B_r$ let $F(X)=\inf\{S\in(-b,b):(S,X)\in W\}$. This is well defined with values in $[-b,b)$, and $(S,X)\in W$ for all $S\in(F(X),b)$. We have $F(0)=0$, since $(s,0)\in W$ for $s\in(0,b)$ and $\sigma(0)\notin M$. If $(S,X)\in W$, $Y\in B_r$ and $|Y-X|<\frac12(S'-S)$ with $S'<b$, then the straight segment from $(S,X)$ to $(S',Y)$ is timelike and rising, so $(S',Y)\in W$ by Step~2. Hence $F(Y)\le F(X)+2|X-Y|$ whenever the right side is less than $b$. We decrease $r$ so that $r<b/16$, keep the name $Z$ for the smaller cylinder and $T$ for its top, and note that the set $W$ of the smaller cylinder is the restriction of the old one. Then $F(Y)\le2|Y|$ and, with the roles reversed, $0=F(0)\le F(Y)+2|Y|$. So $|F|\le b/8$, and
\begin{equation}\label{eq:graph}
W=\{(S,X)\in Z:S>F(X)\},\qquad F(0)=0,\qquad|F(X)-F(Y)|\le2|X-Y|.
\end{equation}
\emph{If $p_j\in W$ converges to a point $(F(X),X)$ with $|X|<r$, then $\theta(p_j)\to\theta_-$.} Otherwise, after passing to a subsequence, $\theta(p_j)\ge s>\theta_-$ for all $j$. The vertical segments from $p_j$ to $T$ lie in $J^-(T)\cap\{\theta\ge s\}$, which is compact in $M$ and closed in $\Mt$. So the vertical segment from $(F(X),X)$ to $T$ lies in $M$, and $(F(X),X)\in W$. This contradicts \eqref{eq:graph}.

\medskip\noindent\emph{Step 4: confinement.} Let $0<q<r/4$, $Q=(q,0)\in W$ and $U=\{|S|<q/4,\ |X|<q/4\}$.

\emph{\textup{(4a)} Let $A\in W\cap U$, and let $(\lambda,u)\mapsto\hat c_\lambda(u)$ be a continuous map on $[0,1]^2$ such that every $\hat c_\lambda$ is a future directed timelike curve of $\hat M$ from $\jmath(A)$ to $\jmath(Q)$. If $\hat c_0$ lies in $\jmath(W)$, then every $\hat c_\lambda$ lies in $\jmath(W)$ and $\varpi\circ\hat c_\lambda$ is rising.} The curves $c_\lambda=\varpi\circ\hat c_\lambda$ are future directed timelike curves of $M$ from $A$ to $Q$. Let $\Lambda$ be the set of $\lambda$ with $c_\lambda\subset Z$. It contains $0$, and it is open because $Z$ is open. If $\lambda\in\Lambda$, then $c_\lambda$ lies in $W$ and is rising by Step~2. So it lies in the compact set
\[
\{|S|\le q,\ |X|\le\tfrac q4+2(S+\tfrac q4)\}\subset\{|S|\le q,\ |X|\le3q\}\subset Z .
\]
Hence $\Lambda$ is closed, and $\Lambda=[0,1]$. Since $\hat c_\lambda$ and $\jmath\circ c_\lambda$ are lifts of $c_\lambda$ with the same initial point, they agree.

\emph{\textup{(4b)} Let $A,B\in W\cap U$, and let $c$ be a future directed timelike curve of $\hat M$ from $\jmath(A)$ to $\jmath(B)$. Then $c$ lies in $\jmath(W)$ and $\varpi\circ c$ is rising. In particular $S_A<S_B$ and $|X_A-X_B|\le2(S_B-S_A)$.} For $P\in U$ we have $|X_P|<\frac q4<\frac12(q-S_P)$, so the straight segment from $P$ to $Q$ is timelike and rising. If $P\in W\cap U$, it lies in $W$ by Step~2. Let $\hat c_0$ be the image under $\jmath$ of the segment from $A$ to $Q$, and let $\hat c_1$ be $c$ followed by the image of the segment from $B$ to $Q$. By assumption $\hat c_0$ can be deformed into $\hat c_1$, and (4a) applies. The bound follows from $|v'|\le2|v^0|$.

\medskip\noindent\emph{Step 5: proof of \textup{(d)}.} Fix $s_0\in(0,q/4)$ and let $A_s=\jmath(s,0)$. The vertical segments show that $A_s\ll A_{s'}$ for $s<s'$, and Step~3 gives $\theta(A_s)\to\theta_-$. If $A_s\ll p\ll A_{s_0}$, then $p$ lies on a timelike curve from $A_s$ to $A_{s_0}$, so $p\in\jmath(W)$ by (4b). On $\jmath(W)$ the map $\varpi$ is injective. The projection of a timelike curve from $A_s$ to $A_{s_0}$ is a rising curve in $W$, and $-\gt(v,v)\le2|v^0|^2$. So its length is at most $\sqrt2\,(s_0-s)\le\sqrt2\,s_0$.

\medskip\noindent\emph{Step 6: the slice.} Fix $s_1\in(0,s_0)$ and $\rho>0$ with $5\rho<s_1$. The functions $F(X)-\ell\cdot X$ with $\ell\in\R^n$ are constant on $B_\rho$ for at most one $\ell$. Fix $\ell$ with $|\ell|\le\frac14$ such that $F(X)-\ell\cdot X$ is not constant on $B_\rho$, and a number $c$ strictly between two of its values. Since $|F(X)-\ell\cdot X|\le\frac94\rho$, all points of the piece of plane $\Pi=\{(c+\ell\cdot X,X):X\in B_\rho\}$ satisfy $|S|<3\rho$. So $\Pi$ lies in $U$. Let
\[
\Sigma=\jmath(\Pi\cap W),\qquad \Xi(\jmath(S,X))=X,\qquad O=\Xi(\Sigma)=\{X\in B_\rho:F(X)-\ell\cdot X<c\}.
\]
By the choice of $Z_0$, $\Sigma$ is spacelike and (b) holds. If $\jmath(A),\jmath(B)\in\Sigma$ and $\jmath(A)\ll\jmath(B)$, (4b) gives $|X_A-X_B|\le2(S_B-S_A)\le\frac12|X_A-X_B|$. So $X_A=X_B$ and $S_A=S_B$, which contradicts $S_A<S_B$. This is (a). For $(S,X)\in\Pi$ we have $|X|<\rho<\frac12(s_1-S)$. So the straight segment from a point of $\Pi\cap W$ to $(s_1,0)$ is timelike and rising, and it lies in $W$ by Step~2. This is the first claim in (e). The second one follows from (4b), as in Step~5.

For (c), choose $X_+,X_-\in B_\rho$ with $F(X_+)-\ell\cdot X_+<c<F(X_-)-\ell\cdot X_-$ and $\delta>0$ such that the closed balls of radius $\delta$ about $X_\pm$ lie in $B_\rho$ and the same inequalities hold on them. Let $P$ be the orthogonal projection of $\R^n$ onto the hyperplane $E$ orthogonal to $X_--X_+$, and let $\Delta\subset E$ be the closed ball of radius $\delta$ about $0$. For $y\in\Delta$ follow the segment from $X_++y$ to $X_-+y$. It lies in $B_\rho$, starts in $O$ and ends outside $O$. Let $X_*$ be its first point outside $O$. Then $F(X_*)=c+\ell\cdot X_*$. As the segment approaches $X_*$, the corresponding points of $\Pi\cap W$ converge to $(F(X_*),X_*)$, so $\theta\to\theta_-$ by Step~3 and $f\to\infty$. Let $R_0$ be the maximum of $f$ on the compact set of points of $\Sigma$ over $X_++\Delta$. For $R>R_0$ the segment meets $\Xi(\{f=R\})$. All points of the segment have the projection $P(X_+)+y$. So $P$ maps $\Xi(\{f=R\})$ onto a set that contains $P(X_+)+\Delta$. Since $P$ does not increase distances, $\cH^{n-1}(\Xi(\{f=R\}))\ge\cH^{n-1}(\Delta)=:\beta>0$.
\end{proof}

For uneven universes we do not know whether all timelike curves can be deformed into each other. Then we use the following version, in which a deformation is needed only for the curves at hand.

\begin{proposition}\label{prop:local}
Assume that some $C^0$-extension of $(M,g)$ has a past witness. Then there are an open set $\mathcal W\subset\hat M$ on which $\varpi$ is injective, numbers $0<s_0<q$ and a future directed timelike curve $s\mapsto A_s\in\mathcal W$, $0<s\le q$, with $\theta(A_s)\to\theta_-$ as $s\to0$, and for every $s_1\in(0,s_0)$ there are a spacelike hypersurface $\Sigma\subset\mathcal W$, a diffeomorphism $\Xi$ from $\Sigma$ onto an open set of $\R^n$ and $\beta>0$ that satisfy \textup{(b)} and \textup{(c)} of Proposition~\ref{prop:slice}, such that:
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item Let $P\in\Sigma$ or $P=A_s$ with $s\le s_0$. Let $(\lambda,u)\mapsto\hat c_\lambda(u)$ be a continuous map on $[0,1]^2$ such that every $\hat c_\lambda$ is a future directed timelike curve of $\hat M$ from $P$ to $A_q$. If $\hat c_0\subset\mathcal W$, then $\hat c_\lambda\subset\mathcal W$ for every $\lambda$.
\item Every $p\in\Sigma$ can be joined to $A_{s_1}$ by a future directed timelike curve in $\mathcal W$.
\item No future directed timelike curve in $\mathcal W$ joins two points of $\Sigma$.
\end{enumerate}
\end{proposition}

\begin{proof}
Steps 1--3, (4a) and the construction of $\Sigma$ and the proof of (b) and (c) in Step~6 do not use that timelike curves can be deformed. Take $\mathcal W=\jmath(W)$, $A_s=\jmath(s,0)$, $s_0<q/4$ and $\Sigma$ from Step~6. Then (i) is (4a), since $\Sigma$ and the points $A_s$ with $s\le s_0$ lie in $\jmath(W\cap U)$. Step~6 shows (ii). A future directed timelike curve in $\mathcal W$ projects to a rising curve in $W$. If it joined two points of $\Sigma$ over $A,B\in\Pi$, then $|X_A-X_B|\le2(S_B-S_A)\le\frac12|X_A-X_B|$ and $S_A<S_B$, which is impossible. This is (iii).
\end{proof}

\section{The flux argument}\label{sec:flux}

\begin{lemma}\label{lem:area}
Let $\Sigma$, $\Xi$, $\beta$ and $\theta$ be as in Proposition~\ref{prop:slice}, and let $\tau$ be a $C^1$ function on $\hat M$ with timelike gradient that increases to the future, such that $\tau(p_j)\to-\infty$ for every sequence $p_j\in\Sigma$ with $\theta(p_j)\to\theta_-$. Then $\int_{\Sigma\cap\{\tau<\tau_1\}}|\iota_{\nabla\tau}\vol_g|=\infty$ for every $\tau_1$.
\end{lemma}

\begin{proof}
Let $h$ be the Riemannian metric induced by $g$ on $\Sigma_1=\Sigma\cap\{\tau<\tau_1\}$, $\nu$ its future unit normal, $V=-\nabla\tau=\alpha\nu+V^{\top}$ with $V^\top$ tangent to $\Sigma_1$, and $|\omega|=|\iota_V\vol_g|$. Then $V$ is timelike and future directed, so $\alpha>0$ and $|V^\top|_h<\alpha$. The gradient of $\tau|_{\Sigma_1}$ with respect to $h$ is $-V^\top$, and $|\omega|$ restricts to $\alpha\,\dd\sigma_h$. The coarea formula gives
\begin{equation}\label{eq:coarea}
\int_{-\infty}^{\tau_1}\cH^{n-1}_h(\{\tau=s\}\cap\Sigma)\,\dd s=\int_{\Sigma_1}|V^\top|_h\,\dd\sigma_h\le\int_{\Sigma_1}|\omega| ,
\end{equation}
where $\cH_h^{n-1}$ is the Hausdorff measure of $(\Sigma_1,h)$. By (c) of Proposition~\ref{prop:slice} for $f=-\tau$ and by (b), for all sufficiently negative $s$,
\[
\cH_h^{n-1}(\{\tau=s\}\cap\Sigma)\ \ge\ 2^{-(n-1)/2}\,\cH^{n-1}(\Xi(\{\tau=s\}\cap\Sigma))\ \ge\ 2^{-(n-1)/2}\beta>0 .
\]
So the left side of \eqref{eq:coarea} is infinite.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:harm}]
Suppose that a $C^0$-extension of $(M,g)$ has a past witness. Apply Proposition~\ref{prop:slice} with $\theta=\tau$ and $\theta_-=-\infty$. From now on we work in $\hat M$. Take $\tau_1<\tau_0$ from (iii) for $K=\hat T$ and put $\Sigma_1=\Sigma\cap\{\tau<\tau_1\}$, $\mathcal S=\{\tau=\tau_1\}$.

Let $V=-\nabla\tau$. This is a $C^1$ vector field, timelike and future directed, with $\dive V=-\Box\tau\ge0$ on $\{\tau<\tau_0\}$. Each maximal integral curve of $V$ is an inextendible timelike curve. It therefore meets the Cauchy hypersurface $\mathcal S$ exactly once. For $p\in\Sigma_1$ let $\pi(p)\in\mathcal S$ be the point where the integral curve through $p$ meets $\mathcal S$. It is later than $p$, because $\tau$ increases along $V$. If $\pi(p)=\pi(p')$ with $p\ne p'$, then $p$ and $p'$ lie on one integral curve of $V$ and are timelike related. This is impossible by Proposition~\ref{prop:slice}(a). So $\pi:\Sigma_1\to\mathcal S$ is injective. It is a local $C^1$ diffeomorphism, because $V$ is transversal to the spacelike hypersurfaces $\Sigma_1$ and $\mathcal S$.

Let $|\omega|=|\iota_V\vol_g|$. This is a positive density on hypersurfaces transversal to $V$ and needs no orientation of $\hat M$. In oriented local charts $\omega=\iota_V\vol_g$ satisfies $\mathcal L_V\omega=(\dive V)\,\omega$ and $\iota_V\omega=0$. Near $p\in\Sigma_1$ we have $\pi(x)=\Phi_{s(x)}(x)$ with the flow $\Phi$ of $V$ and a $C^1$ function $s>0$. The derivative of $s$ contributes only multiples of $V$ to $\dd\pi$, so $\pi^*|\omega|=\Phi_{s(p)}^*|\omega|=\exp\big(\int_0^{s(p)}\dive V\big)\,|\omega|$ at $p$, where the integral is along the integral curve from $p$ to $\pi(p)$. Hence
\begin{equation}\label{eq:flux}
\int_{\Sigma_1}|\omega|\ \le\ \int_{\pi(\Sigma_1)}|\omega|\ =\ \int_{\pi(\Sigma_1)}\sqrt{-g(\nabla\tau,\nabla\tau)}\,\dd\sigma\ <\ \infty .
\end{equation}
The equality holds because $V$ is normal to $\mathcal S$. The integral is finite by (iii), since $\Sigma_1\subset J^-(\hat T)\cap\{\tau<\tau_1\}$.

This contradicts Lemma~\ref{lem:area}.
\end{proof}

\begin{lemma}\label{lem:diag}
Let $a_1,\dots,a_n$ be positive $C^2$ functions on $(\tm,\tpl)$ and $g=-\dd t^2+\sum_ia_i(t)^2(\dd x^i)^2$ on $\hat M=(\tm,\tpl)\times\R^n$, time-oriented by $\partial_t$. Let $\Gamma$ be a discrete group of isometries of $\R^n$ that acts freely and preserves $g$, and $M=(\tm,\tpl)\times\R^n/\Gamma$. The slices $t=\text{const}$ are Cauchy hypersurfaces in $M$ and in $\hat M$, and timelike curves can be deformed in $\hat M$.
\end{lemma}

\begin{proof}
A causal curve can be parametrised by $t$, and then $\sum_ia_i^2(\dot x^i)^2\le1$. On a compact subinterval of $(\tm,\tpl)$ the speed in the complete flat space $\R^n$ or $\R^n/\Gamma$ is bounded. So if $t$ stayed away from $\tm$ or from $\tpl$ along a curve at the corresponding end, the curve would have an end point there. Hence along an inextendible curve $t$ takes every value exactly once. Two future directed timelike curves in $\hat M$ with the same end points are parametrised by the same interval of $t$. If $x_0(t)$ and $x_1(t)$ are their spatial parts, then $(1-\lambda)x_0(t)+\lambda x_1(t)$ is a timelike curve for $0\le\lambda\le1$, because $v\mapsto\sum_ia_i^2(v^i)^2$ is convex.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:bianchi}]
We apply Theorem~\ref{thm:harm} with $\hat M=(\tm,\tpl)\times\R^n$. Fix $t_0$ and let $\tau(t)=-\int_t^{t_0}\dd s/(a_1\cdots a_n)(s)$. Then $\inf\tau=-\infty$ by \eqref{eq:two}, and with $w=a_1\cdots a_n$
\[
\Box\tau=-\frac1w\,(w\,\tau')'=0 .
\]
The level sets are the slices, so by Lemma~\ref{lem:diag} the general hypotheses of Theorem~\ref{thm:harm} and (ii) hold. We may take any $\tau_0$ in (i). For (iii) let $K\subset\hat M$ be compact and let $t_1$ be smaller than all values of $t$ on $K$, with $\tau(t_1)<\tau_0$. Along a past directed causal curve from $K$ the coordinate $x^i$ changes by at most $\int_{\tm}^{t_2}\dd t/a_i<\infty$, where $t_2$ is the maximum of $t$ on $K$. So $x$ stays in a bounded set $A\subset\R^n$. The integral curves of $\nabla\tau$ are the lines $x=\text{const}$. On $\{t_1\}\times\R^n$ we have $\sqrt{-g(\nabla\tau,\nabla\tau)}=1/w$ and $\dd\sigma=w\,\dd x$. So the flux in (iii) is at most the Lebesgue measure of $A$, which is finite.
\end{proof}

The proof uses about $\Gamma$ only that it preserves $g$. So if $a_1=\dots=a_n$, the corollary holds for every discrete group $\Gamma$ of isometries that acts freely.

\begin{remark}[Fluids]\label{rem:fluid}
Let $g$ be as in Corollary~\ref{cor:bianchi} and solve the Einstein equations with a perfect fluid at rest relative to $\partial_t$, $w=a_1\cdots a_n$ and $\vartheta=w'/w$. The equations give $(w\vartheta)'=\frac n{n-1}(\rho-p)\,w$. If $p\le\rho$, then $w\vartheta\le C$ on $(\tm,t_0)$ for a constant $C$, which we take positive. If also $w\to0$ at $\tm$, then $\int_t^{t_0}\dd s/w\ge\frac1C\int_t^{t_0}\vartheta\,\dd s=\frac1C\log\frac{w(t_0)}{w(t)}\to\infty$. So such a universe begins at an edge if $\int_{\tm}\dd t/a_i<\infty$ for every $i$.
\end{remark}

\section{Flat universes}\label{sec:flat}

\subsection{Five cases}

Let $n\ge2$, let $a$ be a positive $C^2$ function on $(\tm,\tpl)$ and let $\Gamma$ be a discrete group of isometries of $\R^n$ that acts freely. We consider
\[
M=(\tm,\tpl)\times\R^n/\Gamma,\qquad g=-\dd t^2+a(t)^2|\dd x|^2,\qquad\hat M=(\tm,\tpl)\times\R^n .
\]
Here no condition is imposed on $a$ unless it is stated. Fix $t_0\in(\tm,\tpl)$ and put
\[
D(t)=\int_t^{t_0}\frac{\dd s}{a(s)},\qquad D_\infty=\lim_{t\to\tm}D(t)\in(0,\infty].
\]
So $g=a^2(-\dd D^2+|\dd x|^2)$, and $D$ decreases towards the future. In $\hat M$ we have $(t,x)\ll(t',x')$ if and only if $|x-x'|<D(t)-D(t')$.

\begin{proposition}\label{prop:three}
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item If $D_\infty<\infty$ and $\int_{\tm}\dd t/a^n=\infty$, then $(M,g)$ begins at an edge.
\item If $D_\infty=\infty$ and $aD\to0$ as $t\to\tm$, then $(M,g)$ begins at an edge.
\item If $D_\infty=\infty$, $a\to0$ and $aD\to\kappa\in(0,\infty)$ as $t\to\tm$, and $\Gamma$ is trivial or infinite cyclic, then $(M,g)$ can be continued to the past.
\item If $D_\infty=\infty$ and $\Gamma$ contains two linearly independent translations, in particular if $D_\infty=\infty$ and $N$ is compact, then $(M,g)$ begins at an edge.
\item If $D_\infty=\infty$, $aD$ is bounded near $\tm$ and $\Gamma$ is neither trivial nor infinite cyclic, then $(M,g)$ begins at an edge.
\end{enumerate}
\end{proposition}

If $\Gamma$ is trivial, $D_\infty=\infty$, $\tm=-\infty$, $a\to0$, $a$ is smooth and $aD\to\infty$, then $(M,g)$ begins at an edge by Ling's theorem \cite[Theorem~1.1]{L}.

\begin{proof}[Proof of \textup{(a)}]
This is Corollary~\ref{cor:bianchi} with $a_1=\dots=a_n=a$, together with the sentence after its proof.
\end{proof}

\begin{proof}[Proof of \textup{(b)}]
Suppose that a $C^0$-extension has a past witness. Apply Proposition~\ref{prop:slice} with $\theta=t$ and the covering $\hat M\to M$, which is possible by Lemma~\ref{lem:diag}. On $\Sigma$ consider
\[
f=D+4r,\qquad r=|x| .
\]
If $p_j\in\Sigma$ and $t(p_j)\to\tm$, then $f(p_j)\ge D(p_j)\to\infty$. So by (c) of the proposition, $\cH^{n-1}(\Xi(E_R))\ge\beta$ for all large $R$, where $E_R=\{f=R\}\subset\Sigma$. We compare the left side with the area of a set of directions. At first we use only $D_\infty=\infty$.

Since $\Sigma\subset J^-(\hat T)$ with $\hat T$ compact, there is a constant $C$ with $r\le C+D$ on $\Sigma$. On $E_R$ this gives $R\le5D+4C$. So $D\to\infty$ uniformly on $E_R$ as $R\to\infty$, and
\begin{equation}\label{eq:ar}
\mu(R):=\sup_{E_R}a\,r\ \le\ \sup_{E_R}\Big(1+\frac CD\Big)aD .
\end{equation}
Two different events with $x=0$ are timelike related. So $\Sigma$ contains at most one such event, and we leave out the value of $R$ that belongs to it.

Consider $\omega=x/r:E_R\to S^{n-1}$. \emph{This map is injective.} Two different points of $E_R$ with the same $\omega$ have different $r$, since $D=R-4r$. Then their values of $D$ differ by four times the distance of their values of $x$, so they are timelike related, which is impossible in $\Sigma$. \emph{$E_R$ is a $C^1$ hypersurface of $\Sigma$ and $\omega$ is a local diffeomorphism.} Let $v\ne0$ be tangent to $\Sigma$ with $\dd f(v)=0$. Since $v$ is spacelike, $4|\dd r(v)|=|\dd D(v)|<|\dd x(v)|$. With $|\dd x(v)|^2=\dd r(v)^2+r^2|\dd\omega(v)|^2$ we get
\[
|\dd x(v)|^2\le\tfrac{16}{15}\,r^2|\dd\omega(v)|^2 ,
\]
and $\dd x(v)\neq0$. So $\dd\omega$ is injective on the kernel of $\dd f$ in $T_p\Sigma$. This kernel has dimension at least $n-1=\dim S^{n-1}$, so its dimension is $n-1$ and $\dd f\ne0$ on $T_p\Sigma$.

For $v$ tangent to $E_R$, Proposition~\ref{prop:slice}(b) and the last display give
\[
|\dd\Xi(v)|^2\le2g(v,v)\le2a^2|\dd x(v)|^2\le\tfrac{32}{15}\,\mu(R)^2\,|\dd\omega(v)|^2 .
\]
So $\Xi\circ\omega^{-1}$, defined on the open set $\omega(E_R)\subset S^{n-1}$, stretches lengths by at most the factor $\frac32\mu(R)$. Therefore, for all large $R$ with at most one exception,
\begin{equation}\label{eq:directions}
\beta\ \le\ \cH^{n-1}(\Xi(E_R))\ \le\ \big(\tfrac32\,\mu(R)\big)^{n-1}\,\cH^{n-1}(\omega(E_R)).
\end{equation}
If $aD\to0$, then $\mu(R)\to0$ by \eqref{eq:ar}, and the right side tends to zero, a contradiction. This is the place where $n\ge2$ is needed.
\end{proof}

\begin{proof}[Proof of \textup{(c)}]
We extend $M$ across $t=\tm$ by coordinates of Eddington--Finkelstein type, as in \cite{GLQ}. Since $a\to0$ there is a smooth positive function $b$ on $(\tm,\tpl)$ with $|b/a-1|\le\min(\frac12,a^3)$, by a partition of unity. With $r=|x|$ let
\[
L(t)=\int_{\tm}^tb\,\dd s,\qquad D_b(t)=\int_t^{t_0}\frac{\dd s}b,\qquad v=r-D_b(t),\qquad\omega=x/r .
\]
Near $\tm$ we have $a\le2\kappa/D$, hence $a\,\dd t=a^2|\dd D|\le4\kappa^2D^{-2}|\dd D|$, so $L$ is finite. Since $b/a\to1$ and $D\to\infty$, also $D_b/D\to1$ and $aD_b\to\kappa$. Let $v$ range over a bounded open interval $J$ and $\omega$ over the cap $\Omega=\{\omega\in S^{n-1}:\omega\cdot e_1>\cos\alpha\}$ with $0<\alpha<\frac\pi2$ and the first unit vector $e_1$. For small $\delta>0$ and $0<L<\delta$ the number $r=v+D_b$ is positive, so $(L,v,\omega)$ are smooth coordinates on an open set $\hat M_\delta\subset\hat M$. From $\dd t=\dd L/b$ and $\dd r=\dd v-\dd L/b^2$,
\begin{equation}\label{eq:null}
g=\frac{a^2-b^2}{b^4}\,\dd L^2-2\,\frac{a^2}{b^2}\,\dd L\,\dd v+a^2\,\dd v^2+a^2(v+D_b)^2\,\dd\omega^2 ,
\end{equation}
where $\dd\omega^2$ is the round metric. As $L\to0$, $|a^2-b^2|/b^4\le C\,a^5/a^4\to0$. So the coefficients converge, uniformly for $v\in J$ and $\omega\in\Omega$, to those of the Lorentzian metric $-2\,\dd L\,\dd v+\kappa^2\dd\omega^2$.

\emph{If $J$ and the Euclidean coordinates are suitably chosen, then $\hat M_\delta\to M$ is injective.} There is nothing to prove if $\Gamma$ is trivial. Let $\Gamma$ be generated by $\gamma$. Since $\gamma$ has no fixed point, it is a screw motion: in suitable Euclidean coordinates $x=(y,z)\in\R\times\R^{n-1}$ it has the form $\gamma(y,z)=(y+\ell,Az)$ with $\ell>0$ and $A\in O(n-1)$. We use these coordinates, so that $e_1$ is the direction of $y$, and take $J$ shorter than $\ell\cos\alpha$. Let $k\ge1$ and let $x=(y,z)$ have direction in $\Omega$, so that $y\ge r\cos\alpha$. Then
\[
|\gamma^kx|-r=\frac{2k\ell y+k^2\ell^2}{|\gamma^kx|+r}\ \ge\ \frac{k\ell\cos\alpha\,(2r+k\ell)}{2r+k\ell}\ \ge\ \ell\cos\alpha .
\]
So at equal times the values of $v$ at $\gamma^kx$ and at $x$ differ by more than the length of $J$, and at most one of the two points lies in $\hat M_\delta$.

Thus $\hat M_\delta$ is isometric to an open set $M_\delta\subset M$. Let $Y=(-\delta,\delta)\times J\times\Omega$ with the metric \eqref{eq:null} for $L>0$ and $-2\,\dd L\,\dd v+\kappa^2\dd\omega^2$ for $L\le0$. It is continuous and Lorentzian. Let $\Mt$ be the union of $M$ and $Y$ glued along $M_\delta=\{L>0\}$. The inclusions are open embeddings. The space is Hausdorff: if $y_j\in Y$, $L(y_j)>0$, converges to a point of $Y$ with $L\le0$, then $L(y_j)\to0$ and $t\to\tm$ at the corresponding points of $M$, which therefore do not converge in $M$. So $\Mt$ is a smooth Hausdorff manifold with a continuous Lorentzian metric and contains $M$ as an open subset with nonempty boundary. The curve $L=s$, $v=v_0+s$, $\omega=\omega_0$ for small $s\ge0$ has $g$-square tending to $-2$ as $s\to0$. So it is timelike up to and including $s=0$ for small $s$, it starts at the boundary, and it is future directed in $M$ because $t$ increases with $L$. After a change of scale it is a past witness.
\end{proof}

\begin{proof}[Proof of \textup{(d)}]
Suppose that a $C^0$-extension has a past witness. Apply Proposition~\ref{prop:slice} with $\theta=t$ and the covering $\hat M\to M$. Let $A_s=(t_s,x_s)$ be the points in (d) of that proposition, $B=A_{s_0}=(t_B,x_B)$, $D_s=D(t_s)$ and $D_B=D(t_B)$. Then $D_s\to\infty$ as $s\to0$. Fix $s_1<s_0$. Since $A_{s_1}\ll B$, the number $h=D_{s_1}-D_B-|x_{s_1}-x_B|$ is positive. For $s<s_1$ we have $A_s\ll A_{s_1}$, so $|x_s-x_{s_1}|<D_s-D_{s_1}$ and
\begin{equation}\label{eq:lens}
|x_s-x_B|\le2R-h,\qquad R=R(s)=\tfrac12(D_s-D_B)\ \longrightarrow\ \infty\quad(s\to0).
\end{equation}
Let $t_*$ be the time with $D(t_*)=\frac12(D_s+D_B)$. Then $A_s\ll(t_*,x)\ll B$ if and only if $x$ lies in the two open balls of radius $R$ about $x_s$ and $x_B$.

If $N$ is compact, $\Gamma$ contains $n\ge2$ linearly independent translations by Bieberbach's theorem \cite[Section~7.5]{Ra}. Let $\gamma_1,\gamma_2\in\R^n$ be linearly independent and such that the translations by them are in $\Gamma$, and let $G=|\gamma_1|+|\gamma_2|$. \emph{For every unit vector $e$ and every integer $k\ge1$ there is $\gamma\ne0$ in the lattice $\mathbb Z\gamma_1+\mathbb Z\gamma_2$ with $|\gamma\cdot e|\le G/(k+2)$ and $|\gamma|\le kG$.} The $(k+1)^2$ numbers $(i\gamma_1+j\gamma_2)\cdot e$ with $0\le i,j\le k$ lie in an interval of length at most $kG$. So two of them differ by at most $kG/((k+1)^2-1)=G/(k+2)$, and $\gamma$ is the difference of the two vectors.

Fix $k$ with $G/(k+2)\le h/4$. For $s<s_1$ let $m$ be the midpoint of $x_s$ and $x_B$, let $e$ be a unit vector in the direction of $x_s-x_B$, or any unit vector if $x_s=x_B$, and take $\gamma$ as above for $e$ and $k$. By \eqref{eq:lens} the distances of $m+\gamma$ from $x_s$ and from $x_B$ are at most
\[
\Big(\big(R-\tfrac h2+\tfrac h4\big)^2+k^2G^2\Big)^{1/2}=\Big(R^2-\tfrac12Rh+\tfrac1{16}h^2+k^2G^2\Big)^{1/2}.
\]
This is less than $R$ if $s$ is small, because $h$, $k$ and $G$ do not depend on $s$. The distances of $m$ itself are at most $R-\frac h2$. So $(t_*,m)$ and $(t_*,m+\gamma)$ are two different points of $\{p:A_s\ll p\ll B\}$ with the same image in $M$. This contradicts Proposition~\ref{prop:slice}(d).
\end{proof}

\begin{proof}[Proof of \textup{(e)}]
A discrete group $\Gamma$ of isometries of $\R^n$ has a free abelian subgroup $\Gamma_0$ of finite index and an affine subspace $E\subset\R^n$ on which $\Gamma_0$ acts effectively as a lattice of translations \cite[Section~5.4]{Ra}. Let $m=\dim E$, which is the rank of $\Gamma_0$. Since $\Gamma$ acts freely, it has no torsion. If $m\le1$, then $\Gamma$ is torsion-free with a trivial or infinite cyclic subgroup of finite index, so it is trivial or infinite cyclic. Hence $m\ge2$. We choose the origin in $E$. Then every $\gamma\in\Gamma_0$ has the form
\[
\gamma x=A_\gamma x+u_\gamma,\qquad u_\gamma\in E,\quad A_\gamma\in O(n),\quad A_\gamma=\mathrm{id}\text{ on }E,
\]
and $\gamma\mapsto u_\gamma$ is an isomorphism onto a lattice in $E$. So the number of $\gamma\in\Gamma_0$ with $|u_\gamma|\le k$ is at least $c_1k^m$ for all $k\ge k_0$, with $c_1>0$.

Suppose that a $C^0$-extension has a past witness. We use $\Sigma$, $f=D+4r$ and $E_R$ as in the proof of (b), and the points $B=A_{s_0}=(t_B,x_B)$ and $B'=A_{s_1}=(t_{B'},x_{B'})$ of Proposition~\ref{prop:slice}(e). Let $D_B=D(t_B)$ and $D_{B'}=D(t_{B'})$. Since $B'\ll B$, the number $h=D_{B'}-D_B-|x_{B'}-x_B|$ is positive. For an event $p=(t,x)$ with $x\ne0$ let $D_p=D(t)$, $r_p=|x|$, $\omega_p=x/|x|$ and $v_p=r_p-D_p$.

\emph{The function $v$ is bounded on $E_R$, uniformly in $R$.} Let $p\in\Sigma$ with $x\neq0$. Since $p\ll B'$, we have $r_p-x_{B'}\cdot\omega_p\le|x-x_{B'}|<D_p-D_{B'}$, that is,
\begin{equation}\label{eq:vup}
v_p<x_{B'}\cdot\omega_p-D_{B'}\le x_B\cdot\omega_p-D_B-h .
\end{equation}
For the lower bound let $\gamma\in\Gamma$ be different from the identity and $\delta=|\gamma(0)|>0$. If $D_p-r_p>2\delta+|x_B|+|D_B|$, there is a time $t'$ such that $D'=D(t')$ satisfies $\delta+|x_B|+|D_B|<D'<D_p-r_p-\delta$. Then the two events $(t',0)$ and $(t',\gamma(0))$ lie in the timelike future of $p$ and in the timelike past of $B$. They have the same image in $M$, which contradicts Proposition~\ref{prop:slice}(e). So $|v_p|\le C_1$ with a constant $C_1$.

\emph{Volumes.} Since $aD$ is bounded, $\mu(R)$ is bounded by \eqref{eq:ar}. So \eqref{eq:directions} gives $\cH^{n-1}(\omega(E_R))\ge c_2>0$ for large $R$. For $\xi\in\omega(E_R)$ let $p(\xi)$ be the unique point of $E_R$ with $\omega_p=\xi$, and let
\[
G_R=\big\{(\xi,v)\in S^{n-1}\times\R:\ \xi\in\omega(E_R),\ v_{p(\xi)}+\tfrac h8<v<v_{p(\xi)}+\tfrac h2\big\}.
\]
This set is open, because $p\mapsto\omega_p$ is a homeomorphism of $E_R$ onto an open set. Its volume for the product measure is at least $\frac38h\,c_2$. The group $\Gamma_0$ acts on $S^{n-1}\times\R$ by $\gamma(\xi,v)=(A_\gamma\xi,\,v+u_\gamma\cdot\xi)$. This is an action because $A_\gamma\xi$ and $\xi$ have the same component in $E$, and it preserves the product measure. For $|u_\gamma|\le k$ the set $\gamma G_R$ lies in $S^{n-1}\times[-C_1-k,\,C_1+h+k]$, whose volume grows linearly in $k$. The number of such $\gamma$ is at least $c_1k^m$ with $m\ge2$. So there is a $k$, independent of $R$, for which the sets $\gamma G_R$ cannot be pairwise disjoint. Hence there is $\gamma\in\Gamma_0$, $\gamma\neq\mathrm{id}$, $|u_\gamma|\le2k$, and a point $(\xi,v)\in G_R$ with $(\xi',v')=(A_\gamma\xi,v+u_\gamma\cdot\xi)\in G_R$.

\emph{The collision.} We use that $|\lambda\xi+w|\le\lambda+w\cdot\xi+\frac{|w|^2}{2\lambda}$ for $\xi\in S^{n-1}$, $w\in\R^n$ and $\lambda\ge|w|$. Let $D_*$ be a large number, $D(t_*)=D_*$ and $r_*=D_*+v$. Consider the event $q=(t_*,r_*\xi)$ and its image $\gamma q=(t_*,r_*\xi'+u_\gamma)$. Let $p=p(\xi)$ and $p'=p(\xi')$.
\begin{itemize}[nosep]
\item $q\ll B$, because $|r_*\xi-x_B|-(D_*-D_B)\le v-x_B\cdot\xi+D_B+\frac{|x_B|^2}{2r_*}<-\frac h2+\frac{|x_B|^2}{2r_*}$ by \eqref{eq:vup}. This is negative if $D_*$ is large.
\item $\gamma q\ll B$, because $u_\gamma\cdot\xi'=u_\gamma\cdot\xi$ and in the same way $|r_*\xi'+u_\gamma-x_B|-(D_*-D_B)\le v'-x_B\cdot\xi'+D_B+\frac{(2k+|x_B|)^2}{2r_*}<0$ if $D_*$ is large.
\item $p\ll q$, because $r_p-r_*=D_p-D_*-(v-v_p)$ lies in $(0,D_p-D_*)$ if $R$ is large.
\item $p'\ll\gamma q$, because $|r_{p'}\xi'-r_*\xi'-u_\gamma|-(D_{p'}-D_*)\le v_{p'}-v'+\frac{4k^2}{2(r_{p'}-r_*)}<-\frac h8+\frac{2k^2}{r_{p'}-r_*}$. This is negative if $R$ is large.
\end{itemize}
Here $D_*$ is chosen first, depending on $h$, $k$, $C_1$ and $B$ only, and then $R$. This is possible, because $D\to\infty$ uniformly on $E_R$ as $R\to\infty$ and $|v|\le C_1$ there. Since $\Gamma$ acts freely, $q$ and $\gamma q$ are two different events. They have the same image in $M$, and both lie in the set on which $\varpi$ is injective by Proposition~\ref{prop:slice}(e). This is a contradiction.
\end{proof}

\subsection{Finite conformal past with any bounded pressure ratio}

\begin{proposition}\label{prop:five}
Let $D_\infty<\infty$ and $a\to0$ as $t\to\tm$, and suppose that, for some constant $k$,
\begin{equation}\label{eq:upper}
H>0\qquad\text{and}\qquad H'\ge-kH^2\qquad\text{on }(\tm,t_0).
\end{equation}
Let $w$ be a positive $C^2$ function on $M$ that converges locally uniformly to a positive continuous function on $\R^n/\Gamma$ as $t\to\tm$. Then $(M,w^2g)$ begins at an edge, for every $\Gamma$.
\end{proposition}

For $w=1$ this is the statement that we need for Theorems~\ref{thm:main} and~\ref{thm:lower}. The proof follows the curve that enters from the extension and looks at events close to one light ray. If the metric could be continued, then to leading order these events would behave as in Minkowski space, where the squared time separation from a fixed event is an affine function along a light ray. Five events suffice to see that this forces $1/a$ to be an affine function of conformal time, as in de Sitter space, and \eqref{eq:upper} excludes that at a finite conformal time. The method adapts the one of the Lean proof in \cite{P1}.

\begin{proof}
\emph{Step 1: the scale factor at record times.} Let $\eta=D_\infty-D=\int_{\tm}^t\dd s/a$, $\hat a(\eta)=a$ and $b=\hat a/\hat a_\eta=1/(aH)$, where the index denotes the derivative. By \eqref{eq:upper},
\[
b_\eta=a\,\frac{\dd}{\dd t}\frac1{aH}=\frac{\dd}{\dd t}\Big(\frac1H\Big)-1\le k-1
\]
for small $\eta>0$. We may take $k\ge2$. Since $\int_0\dd\eta/b=\int_0\dd\log\hat a=\infty$, $b$ is not bounded below by a positive constant near $0$. So there are $\eta'\to0$ with $b(\eta')\to0$, and integration from $\eta'$ gives $0<b(\eta)\le(k-1)\eta$. Hence there are $\eta_j\to0$ with
\[
b_j:=b(\eta_j)=\max_{(0,\eta_j]}b .
\]
Let $\ell=\frac1{4(k-1)}$. For $-\ell\le s\le0$ we have $\eta_j+b_js\ge\frac34\eta_j>0$ and $b_j(1+(k-1)s)\le b(\eta_j+b_js)\le b_j$. So $\hat a_j(s)=\hat a(\eta_j+b_js)/\hat a(\eta_j)$ satisfies
\begin{equation}\label{eq:slope}
1\le\frac{\dd}{\dd s}\log \hat a_j(s)\le\frac1{1+(k-1)s}\le2,\qquad \hat a_j(0)=1 .
\end{equation}
After passing to a subsequence, $\hat a_j\to\mathsf A$ uniformly on $[-\ell,0]$, with a continuous function $\mathsf A>0$, and
\begin{equation}\label{eq:Blimit}
-s\ \le\ -\log\mathsf A(s)\ \le\ \int_s^0\frac{\dd\varsigma}{1+(k-1)\varsigma}\qquad(-\ell\le s\le0).
\end{equation}
\emph{We claim that a past witness would force $1/\mathsf A$ to be affine on $(-\ell,0)$.} This is a contradiction. Indeed, by \eqref{eq:Blimit} then $\mathsf A(0)=1$ and $(\log\mathsf A)'(0^-)=1$, so $1/\mathsf A(s)=1-s$. But $\log(1-s)<-s$ for $s<0$, against the first inequality in \eqref{eq:Blimit}.

\medskip\noindent\emph{Step 2: thin diamonds in the chart.} Suppose that some $C^0$-extension of $(M,w^2g)$ has a past witness. The metrics $g$ and $w^2g$ have the same timelike curves, so Lemma~\ref{lem:diag} allows us to apply Proposition~\ref{prop:slice} with $\theta=t$ and $\hat M=(\tm,\tpl)\times\R^n$. From its proof we take over only the chart with the coordinates $(S,X)$, the sets $W\subset Z$, the lift $\jmath$ with $\gt=w^2g$ on $W$, and the entering curve $s\mapsto A_s$, whose image in the chart is vertical. We call it the axis. All other letters have the meaning given here. In the coordinates $(\eta,x)$ the axis is a graph $x=x(\eta)$ with $|x_\eta|<1$, so $x(\eta)$ has a limit $x_*$ as $\eta\to0$. Let $w_*>0$ be the limit of $w$ at $x_*$. For large $j$ let $P^\pm_j$ be the points of the axis at $\eta=\eta_j$ and $\eta=\eta_j-b_j\ell$. Translate and rotate $\R^n$ and use the coordinates $(s,y)$ with $\eta=\eta_j+b_js$ and $x=b_jy+\text{const}$, such that
\[
P_j^-=(-\ell,0),\qquad P_j^+=(0,\ell(1-\epsilon_j)e_1),\qquad0<\epsilon_j\le1 .
\]
With $\Lambda_j=b_j\hat a(\eta_j)w_*$ the metric is
\[
w^2g=\Lambda_j^2\,w_j^2\hat a_j(s)^2\,(-\dd s^2+|\dd y|^2),\qquad w_j=w/w_* .
\]
Let $\Diamond_j=\{p\in\hat M:P^-_j\ll p\ll P^+_j\}$. Its points have $x$-distance at most $2b_j\ell$ from $x(\eta_j)$, so $w_j\to1$ uniformly on $\Diamond_j$. Write $(S_j^\pm,0)$ for the chart coordinates of $P_j^\pm$. They tend to $0$.

The piece of the axis from $P_j^-$ to $P_j^+$ is a timelike curve $y(s)$, and $1-|y'|^2\le2(1-y'_1)$. Since $\hat a_j\le1$, its length for $w^2g$ is at most
\[
(1+o(1))\,\Lambda_j\int_{-\ell}^0\sqrt{2(1-y_1')}\,\dd s\ \le\ (1+o(1))\,\Lambda_j\,\ell\sqrt{2\epsilon_j} .
\]
In the chart it is vertical and $\gt$ is close to the Minkowski metric $\mathsf m=-\dd S^2+|\dd X|^2$, so its length is $(1+o(1))(S_j^+-S_j^-)$. Put $\lambda_j=\Lambda_j\sqrt{\epsilon_j}$. It tends to zero, because $b_j\le(k-1)\eta_j$ and $a\to0$. So $S_j^+-S_j^-\le2\ell\lambda_j$ for large $j$. By (4b) every point of $\Diamond_j$ lies in $\jmath(W)$, on a rising curve from $P_j^-$ to $P_j^+$. Hence in the rescaled chart coordinates
\[
z=\lambda_j^{-1}(S-S_j^-,X)\in\R^{1+n}
\]
the sets $\Diamond_j$ lie in a fixed compact set, and the components of $\lambda_j^{-2}\gt$ tend to those of $\mathsf m$ uniformly on bounded sets of $z$.

\medskip\noindent\emph{Step 3: time separations in the limit.} For $p,p'\in\hat M$ with $p\ll p'$ let $\mathsf d_j(p,p')$ be $\Lambda_j^{-1}$ times the supremum of the lengths for $w^2g$ of the future directed timelike curves from $p$ to $p'$ in $\hat M$. For $\zeta\in\R^{1+n}$ write $[\zeta]^2=-\mathsf m(\zeta,\zeta)$. Let $p_j,p_j'\in\Diamond_j$ have rescaled chart positions that converge to $z,z'$.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item \emph{If $p_j\ll p'_j$ for all $j$, then $z'-z$ is zero or future causal for $\mathsf m$, and $\mathsf d_j(p_j,p_j')^2/\epsilon_j\to[z'-z]^2$.}
\item \emph{If $p_j'-p_j$ is a null vector $(c_j,c_je)$ with $c_j>0$, $|e|=1$ in the coordinates $(s,y)$ for all $j$, then $z'-z$ is zero or future null for $\mathsf m$.}
\end{enumerate}
Let $p_j\ll p_j'$. Every timelike curve from $p_j$ to $p_j'$ can be prolonged to the points $P_j^\pm$, so it lies in $\Diamond_j$ and in $\jmath(W)$, and it is rising. There are $\kappa_j\to0$ such that on a large ball of $z$ the metric $\mathsf m_j=\mathsf m-\kappa_j|\cdot|^2$, with constant coefficients, satisfies $-\lambda_j^{-2}\gt(v,v)\le-\mathsf m_j(v,v)$ for all $v$. For $\mathsf m_j$ the straight chord is causal and is at least as long as the curve. So $\limsup\mathsf d_j^2/\epsilon_j\le[z'-z]^2$, and $z'-z$ is zero or future causal. If $[z'-z]^2>0$, then for large $j$ the straight segment between the two rescaled positions is rising and timelike for $\gt$. It lies in the convex set $Z$ and starts in $W$, so it lies in $W$ by Step~2 of the proof of Proposition~\ref{prop:slice}. Its image under $\jmath$ is a future directed timelike curve from $p_j$ to $p_j'$, which gives $\liminf\mathsf d_j^2/\epsilon_j\ge[z'-z]^2$. If $[z'-z]^2=0$ there is nothing more to show. This is (i).

In (ii) the null segment from $p_j$ to $p_j'$ lies in $\Diamond_j$, because $P_j^-\ll p_j$ and $p_j'\ll P_j^+$. Its image in the chart is a causal curve, and $S$ increases along it, since $\partial_S$ is timelike and future directed on $W$. As before, $z'-z$ is zero or future causal. If it were timelike, the straight segment in the chart would show $p_j\ll p'_j$ for large $j$. But a null vector does not join two timelike related points of $\hat M$, where $p\ll p'$ means $|y-y'|<s'-s$. This is (ii).

\medskip\noindent\emph{Step 4: five events.} Let $(\varsigma_0,\varsigma_1)$ be an interval with closure in $(-\ell,0)$ and $\varsigma_1-\varsigma_0<\ell/2$. Then there is $\alpha\in(0,1)$ with $1+2\varsigma_1/\ell<\alpha<2(\varsigma_0+\ell)/\ell$. Let $s_1<s_2<s_3<T$ be in this interval, $0<\vartheta^2<2(T-s_3)$ and $0<\delta<1$. Consider
\begin{align*}
P_i&=\big(s_i,\ (s_i+\ell-\alpha\epsilon_j\ell)\,e_1\big)\qquad(i=1,2,3),\\
Q_\nu&=\big(T,\ (T+\ell-\alpha\epsilon_j\ell-\epsilon_j\delta^2)\,e_1+\nu\sqrt{\epsilon_j}\,\delta\vartheta\,e_2\big)\qquad(\nu=0,1).
\end{align*}
\emph{For small $\delta$ and all $j$ they lie in $\Diamond_j$.} For a point $(s,(s+\ell-\alpha\epsilon_j\ell)e_1)$ with $\varsigma_0\le s\le\varsigma_1$, the squared time difference minus the squared distance is
\[
\alpha\epsilon_j\ell\,\big(2(s+\ell)-\alpha\epsilon_j\ell\big)\quad\text{for }P_j^-,\qquad(1-\alpha)\epsilon_j\ell\,\big({-2s}-(1-\alpha)\epsilon_j\ell\big)\quad\text{for }P_j^+ .
\]
Both are at least a positive constant times $\epsilon_j$, by the choice of $\alpha$. Passing from such a point to $Q_\nu$ changes them by $O(\epsilon_j\delta^2)$.

For fixed $\delta$ pass to a subsequence for which the rescaled chart positions of the five events converge, to $z_1,z_2,z_3$ and $\zeta_0,\zeta_1$. The differences $P_2-P_1$, $P_3-P_2$ and $P_3-P_1$ are null. By (ii) the limits $z_2-z_1$, $z_3-z_2$ and their sum are zero or future null. Two future null vectors whose sum is null are parallel. So $z_1,z_2,z_3$ lie on one null line, and along a null line both functions $z\mapsto[\zeta_\nu-z]^2$ are affine. Therefore the three points
\begin{equation}\label{eq:three}
\big([\zeta_0-z_i]^2,\ [\zeta_1-z_i]^2\big)\in\R^2,\qquad i=1,2,3,
\end{equation}
lie on a line.

We compute them from the model. Let $d_i=T-s_i$. The difference of $d_i$ and the distance of $P_i$ and $Q_\nu$ is
\[
q_{i\nu}=d_i-\sqrt{(d_i-\epsilon_j\delta^2)^2+\nu\,\epsilon_j\delta^2\vartheta^2}=\epsilon_j\delta^2\Big(1-\frac{\nu\vartheta^2}{2d_i}+O(\delta^2)\Big),
\]
uniformly in $j$, and it is positive for small $\delta$, so $P_i\ll Q_\nu$. Let $U_{ij}=\int_{s_i}^T\hat a_j^2\,\dd s$. For the metric $\hat a_j^2(-\dd s^2+|\dd y|^2)$ the supremum $\mathsf d$ of the lengths of timelike curves from $P_i$ to $Q_\nu$ satisfies, for small $\delta$,
\begin{equation}\label{eq:dd}
2q_{i\nu}U_{ij}\Big(1-\frac{q_{i\nu}}{2U_{ij}}\Big)\ \le\ \mathsf d^2\ \le\ 2q_{i\nu}U_{ij} .
\end{equation}
For the upper bound let $e$ be the unit vector in the direction of the chord. Then $1-|y'|^2\le2(1-y'\cdot e)$, and the Cauchy--Schwarz inequality gives $\mathsf d^2\le U_{ij}\int2(1-y'\cdot e)\,\dd s=2q_{i\nu}U_{ij}$. For the lower bound take $y'=(1-q_{i\nu}\hat a_j^2/U_{ij})\,e$. Since $\hat a_j\le1$ and $U_{ij}$ is bounded below, this speed lies in $(0,1)$ for small $\delta$. The curve joins the two events, and its length is
\[
\int_{s_i}^T\hat a_j^2\Big(\frac{q_{i\nu}}{U_{ij}}\Big)^{1/2}\Big(2-\frac{q_{i\nu}\hat a_j^2}{U_{ij}}\Big)^{1/2}\dd s\ \ge\ \big(q_{i\nu}U_{ij}\big)^{1/2}\Big(2-\frac{q_{i\nu}}{U_{ij}}\Big)^{1/2}.
\]
All timelike curves between the two events lie in $\Diamond_j$, where $w_j\to1$ uniformly. Let $U_i=\int_{s_i}^T\mathsf A^2\,\dd s=\lim_jU_{ij}$. By (i) and \eqref{eq:dd},
\[
[\zeta_\nu-z_i]^2=2\delta^2\,U_i\Big(1-\frac{\nu\vartheta^2}{2d_i}\Big)+O(\delta^4).
\]
Divide the points \eqref{eq:three} by $2\delta^2$ and let $\delta\to0$. Being on a line is a closed condition. So the points $\big(U_i,\,U_i(1-\vartheta^2/(2d_i))\big)$ lie on a line, and then so do the points $(U_i,U_i/d_i)$, $i=1,2,3$.

\medskip\noindent\emph{Step 5: conclusion.} Fix $T$ in the interval and let $U(s)=\int_s^T\mathsf A^2$ for $s\in(\varsigma_0,T)$. We have shown that any three of the points $(U(s),U(s)/(T-s))$ lie on a line. The values $U(s)$ are different, so there are constants with $U(s)/(T-s)=\mu\,U(s)+\mu_0$, and $s\to T$ gives $\mu_0=\mathsf A(T)^2>0$. Hence
\[
U(s)=\frac{\mu_0(T-s)}{1-\mu(T-s)},\qquad\mathsf A(s)^2=-U'(s)=\frac{\mu_0}{(1-\mu(T-s))^2}.
\]
So $1/\mathsf A$ is affine on $(\varsigma_0,T)$. The interval and $T$ were arbitrary, so $1/\mathsf A$ is affine on $(-\ell,0)$. This proves the claim in Step~1.
\end{proof}

\subsection{Proof of the classification}

\begin{lemma}\label{lem:aD}
Let $a\to0$ and $H>0$ near $\tm$, and suppose that $H$ has a limit $H_*\in(0,\infty]$ as $t\to\tm$. Then $aD\to1/H_*$, with $1/\infty=0$. If $H_*<\infty$, then $\tm=-\infty$ and $D_\infty=\infty$.
\end{lemma}

\begin{proof}
Decrease $t_0$ so that $H>0$ on $(\tm,t_0]$. This changes $D$ by a constant, which does not matter since $a\to0$. Use $y=\log(a(t_0)/a(t))\in(0,\infty)$ as a variable on $(\tm,t_0)$. As $\dd y=-H\,\dd t$,
\begin{equation}\label{eq:aD}
D=\frac1{a(t_0)}\int_0^y\frac{e^{u}}{H(u)}\,\dd u,\qquad aD=\int_0^y\frac{e^{u-y}}{H(u)}\,\dd u\ \longrightarrow\ \frac1{H_*}\quad(y\to\infty),
\end{equation}
where $H(u)$ is the value of $H$ at the time with $y=u$. If $H_*<\infty$, then $1/H$ is bounded below by a positive constant near $\tm$, so $D_\infty=\infty$ and $t_0-\tm=\int_0^\infty\dd y/H=\infty$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Since $H$ is nonincreasing in $t$ and positive, $H_*=\lim_{t\to\tm}H\in(0,\infty]$ exists, and $H$ is bounded on $(\tm,t_0)$ if and only if $H_*<\infty$. Let $H_*=\infty$. If $D_\infty=\infty$, then $aD\to0$ by Lemma~\ref{lem:aD}, and Proposition~\ref{prop:three}(b) applies. If $D_\infty<\infty$, Proposition~\ref{prop:five} applies with $w=1$. In both cases the universe begins at an edge, for every $\Gamma$. Let $H_*<\infty$. By Lemma~\ref{lem:aD}, $D_\infty=\infty$ and $aD\to1/H_*$. If $\Gamma$ is trivial or infinite cyclic, the universe can be continued to the past by Proposition~\ref{prop:three}(c) with $\kappa=1/H_*$. Otherwise it begins at an edge by Proposition~\ref{prop:three}(e). If $N$ is compact, then $\Gamma$ contains $n\ge2$ linearly independent translations, so it is neither trivial nor infinite cyclic.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:lower}]
If $D_\infty=\infty$, use Proposition~\ref{prop:three}(d), and if $D_\infty<\infty$, use Proposition~\ref{prop:five}. Neither needs $H'\le0$. Let $n\le3$ and let $\Gamma$ be neither trivial nor infinite cyclic. In the notation of the proof of Proposition~\ref{prop:three}(e), $m\ge2$, and every $\gamma\in\Gamma_0$ acts on the orthogonal complement of $E$, whose dimension is at most one, as an element of $O(n-m)$. So $\gamma^2$ is a translation, and $\Gamma$ contains $m\ge2$ linearly independent translations.
\end{proof}

\begin{remark}[Without $p\ge-\rho$]\label{rem:lower}
For a general $\Gamma$ the proof uses $H'\le0$ only to see that $H$ has a limit in $(0,\infty]$. So Theorem~\ref{thm:main} holds as it stands if $H'\le0$ is replaced by the existence of this limit. Some such condition is needed. For $N=\R^3$ let $a=e^{t}P(t)$, where $P$ is smooth, periodic and close to $1$, but not constant. Then $H$ lies between positive constants and $H'\ge-kH^2$ for some $k$, but $H$ has no limit, and this universe begins at an edge although $H$ is bounded, by the result of \cite{Cyc}.

Without any condition on the pressure, $H$ can also be unbounded although the universe can be continued. Take $N=\R^n$, a smooth function $\psi\ge0$ with support in $(-\frac14,\frac14)$ and $\psi(0)=1$, and
\[
a=\frac1F,\qquad F(D)=D+\int_1^D\sum_{j\ge2}j\,\psi\big(j^3(s-j)\big)\,\dd s,\qquad\dd t=-a\,\dd D .
\]
The integrals of the bumps have a finite sum, so $aD\to1$ and $t\to-\infty$, and Proposition~\ref{prop:three}(c) applies. But $H=F'(D)\ge1$ takes the values $1+j$ at $D=j$. Here $p/\rho$ is unbounded in both directions.
\end{remark}

\section{Scalar fields}\label{sec:sf}

Let $V\in C^2(\R^m)$ satisfy \eqref{eq:Vlow}, let $\cP$ be as in the introduction and $H(\phi,v)=\big(\tfrac{2}{n(n-1)}(\tfrac12|v|^2+V(\phi))\big)^{1/2}>0$ on $\cP$. Equations \eqref{eq:sf} are the flow of the $C^1$ vector field
\[
\mathcal F(\phi,v)=(v,\,-nH v-\nabla V(\phi))\qquad\text{on }\cP .
\]
Differentiating the constraint gives along every solution
\begin{equation}\label{eq:Hdot}
H'=-\frac{|v|^2}{n-1},\qquad H'+nH^2=\frac{2V(\phi)}{n-1}.
\end{equation}
We follow the solutions into the past and measure time by $u=-\log a\ge0$. Since $\dd u=-H\,\dd t$, they are the integral curves of the $C^1$ vector field
\[
\mathcal X=-\frac1H\,\mathcal F\qquad\text{on }\cP,\qquad\text{and}\qquad\frac{\dd H}{\dd u}=\frac{|v|^2}{(n-1)H}\ge0 .
\]

\begin{lemma}\label{lem:global}
Let $\kappa_0=2/(2-q)$ with the exponent $q$ of \eqref{eq:Vlow}.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item For $R,h>0$ there is a constant $C$ such that every solution with $|\phi(0)|\le R$ and $H(0)\ge h$ satisfies $|\phi(u)|\le C(1+u)^{\kappa_0}$ for all $u\ge0$ in its interval of existence.
\item Every solution exists for all $u\ge0$, and $u\to\infty$ corresponds to $t\to\tm$. So $a\to0$ as $t\to\tm$. There is a constant $C'$, depending on the solution, with $H\le C'e^{nu}$, and $\int_{\tm}\dd t/a^n=\infty$.
\item $\dive\mathcal X=nm$. The flow $\Phi_u$ of $\mathcal X$ for time $u\ge0$ is an injective map $\cP\to\cP$ that multiplies volumes by $e^{nmu}$.
\item If $V\ge0$, then $\tpl=\infty$.
\end{enumerate}
\end{lemma}

\begin{proof}
For $u\ge0$ we have $H\ge H(0)$. By the constraint and \eqref{eq:Vlow},
\begin{equation}\label{eq:vbound}
|v|^2=n(n-1)H^2-2V\le n(n-1)H^2+2c\,(1+|\phi|)^q .
\end{equation}
So $|\dd\phi/\dd u|=|v|/H\le C_1(1+|\phi|)^{q/2}$, where $C_1$ depends only on $n$, $c$ and $h$. Since $q/2<1$, integration gives (a). Next
\[
\frac{\dd H^2}{\dd u}=\frac{2|v|^2}{n-1}\le2nH^2+\frac{4c}{n-1}(1+|\phi|)^q ,
\]
and $(1+|\phi|)^q$ grows at most polynomially, so $H^2\le C'^2e^{2nu}$. Hence on bounded intervals of $u$ the state stays in a compact subset of $\cP$, and the solution exists for all $u\ge0$. If $t$ had a limit $t_1>\tm$ as $u\to\infty$, then $u=\int_t^0H\,\dd t$ would be bounded, because $H$ is bounded on $[t_1,0]$. So $t\to\tm$. Finally $\int_{\tm}^0\dd t/a^n=\int_0^\infty e^{nu}\,\dd u/H\ge\int_0^\infty\dd u/C'=\infty$. This proves (b).

From $n(n-1)H\,\partial_vH=v$ we get $\dive\mathcal F=-nmH-\frac{|v|^2}{(n-1)H}$. The derivative of $H$ along $\mathcal F$ is $-|v|^2/(n-1)$. So
\[
\dive\mathcal X=-\frac{\dive\mathcal F}H+\frac{\mathcal F(H)}{H^2}=nm+\frac{|v|^2}{(n-1)H^2}-\frac{|v|^2}{(n-1)H^2}=nm .
\]
The flow is injective by uniqueness, and its Jacobian determinant is $e^{nmu}$. This is (c).

Let $V\ge0$. For $t\ge0$ we have $H\le H(0)$, so $|v|$ is bounded and $\phi$ is bounded on bounded intervals. By \eqref{eq:Hdot}, $(1/H)'=-H'/H^2\le n$, so $H\ge H(0)/(1+nH(0)t)$ is bounded below on bounded intervals. So the state stays in a compact subset of $\cP$ on bounded intervals, and $\tpl=\infty$.
\end{proof}

\begin{proposition}\label{prop:null}
Let $\kappa>\kappa_0+\frac1m$. For almost every state in $\cP$ the solution satisfies $H\ge e^{nu}u^{-\kappa}$ for all sufficiently large $u$.
\end{proposition}

\begin{proof}
We may replace $\kappa$ by a smaller number that still satisfies the condition, so it is enough to show $H\ge e^{-n}e^{nu}u^{-\kappa}$ for large $u$. Let $K\subset\cP$ be the set of states with $|\phi|\le R$ and $H\ge h$, where $R,h>0$. For integers $j\ge1$ let $B_j$ be the Borel set of states in $K$ for which $H\le e^{nj}j^{-\kappa}$ at $u=j$. By Lemma~\ref{lem:global}(a) and \eqref{eq:vbound}, $\Phi_j(B_j)$ lies in a set of the form
\[
|\phi|\le C_2\,j^{\kappa_0},\qquad|v|\le C_2\,e^{nj}j^{-\kappa},
\]
with $C_2$ independent of $j$. So with $|\cdot|$ for the volume in $\R^{2m}$, Lemma~\ref{lem:global}(c) gives
\[
|B_j|=e^{-nmj}\,|\Phi_j(B_j)|\le C_3\,e^{-nmj}\,j^{m\kappa_0}\,e^{nmj}j^{-m\kappa}=C_3\,j^{-m(\kappa-\kappa_0)} .
\]
The exponent is less than $-1$, so the sum over $j$ is finite. By the Borel--Cantelli lemma almost every state in $K$ lies in only finitely many of the sets $B_j$. For such a state and $j\le u\le j+1$ with $j$ large, $H(u)\ge H(j)\ge e^{nj}j^{-\kappa}\ge e^{-n}e^{nu}u^{-\kappa}$. Countably many sets $K$ cover $\cP$.
\end{proof}

\begin{lemma}\label{lem:two}
Let $(M,g)$ be time-oriented. Every $C^0$-extension of $(M,g)$ has a past witness or a future witness.
\end{lemma}

\begin{proof}
This is \cite[Lemma~8.1]{P5}, which adapts \cite[Lemma~2.17]{S18}. See also \cite[Lemma~1.8]{S23}. We repeat the argument. Let $q\in\partial\iota(M)$, and take a chart at $q=0$ with $\gt$ equal to the Minkowski metric at $0$ and a ball about $0$ on which every vector $v$ with $|v^0|>2|v'|$ is timelike. Let $q'=(-\epsilon,0)$ lie in this ball. If $q'\in\iota(M)$, consider the straight segment from $q'$ to $q$. Otherwise choose a point of $\iota(M)$ at distance less than $\epsilon/4$ from $q$ and consider the segment from it to $q'$. In both cases the segment is timelike, starts in the open set $\iota(M)$ and ends outside. Stop it at its first point outside $\iota(M)$ and run it backwards. This is a past witness or a future witness.
\end{proof}

\begin{lemma}\label{lem:future}
Let $(M,g)$ be as at the beginning of Section~\ref{sec:flat}, let $\tpl=\infty$ and $a\ge a_*>0$ on $[t_1,\infty)$ for some $t_1$. Then no $C^0$-extension of $(M,g)$ has a future witness.
\end{lemma}

\begin{proof}
For $N=\R^n$ this is a special case of \cite[Theorem~3.6]{GLS}, since the spacetime is future timelike complete. Proposition~\ref{prop:slice}(d) gives a short proof. A future witness is a past witness for the opposite time orientation, for which $\theta=-t$ increases to the future. By Lemma~\ref{lem:diag} the proposition applies with $\theta_-=-\infty$. In terms of the original time orientation it gives points $A_s=(t_s,x_s)\in\hat M$, $0<s\le s_0$, such that $A_{s'}\ll A_s$ for $s<s'$, $t_s\to\infty$ as $s\to0$, and every timelike curve from $A_{s_0}$ to $A_s$ has length at most $C$.

Let $B=A_{s_1}=(t_B,x_B)$ with $s_1<s_0$ so small that $t_B\ge t_1$. Timelike curves from $B$ to $A_s$ can be prolonged to curves from $A_{s_0}$, so their length is at most $C$ too. Let $\eta(t)=\int_{t_B}^t\dd u/a$, fix $s_2<s_1$ and put $h=\eta(t_{s_2})-|x_{s_2}-x_B|>0$. For $s<s_2$ we have $|x_s-x_{s_2}|<\eta(t_s)-\eta(t_{s_2})$, hence $|x_s-x_B|\le\eta_s-h$ with $\eta_s=\eta(t_s)$. The curve
\[
t\longmapsto\Big(t,\ x_B+\frac{\eta(t)}{\eta_s}(x_s-x_B)\Big),\qquad t_B\le t\le t_s,
\]
joins $B$ to $A_s$, and its speed satisfies $a|\dot x|=|x_s-x_B|/\eta_s\le1-h/\eta_s$. So it is timelike, and its length is at least
\[
\Big(1-\big(1-\tfrac h{\eta_s}\big)^2\Big)^{1/2}(t_s-t_B)\ \ge\ \Big(\frac h{\eta_s}\Big)^{1/2}(t_s-t_B)\ \ge\ \big(h\,a_*\,(t_s-t_B)\big)^{1/2},
\]
because $\eta_s\le(t_s-t_B)/a_*$. This tends to infinity as $s\to0$, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sf}]
Let $(\phi_0,v_0)\in\cP$. The scale factor is of class $C^3$, $a\to0$ at $\tm$ and $H$ is nonincreasing in $t$. Let $H_*=\lim_{t\to\tm}H\in(0,\infty]$. Where $V<0$ we have $p>\rho$, and we have no bound for $p/\rho$. So we use Proposition~\ref{prop:three} and not Theorem~\ref{thm:main}. If $D_\infty<\infty$, then $H_*=\infty$ by Lemma~\ref{lem:aD}, and by Lemma~\ref{lem:global}(b) and Proposition~\ref{prop:three}(a) the universe begins at an edge, for every $\Gamma$. If $D_\infty=\infty$, then $aD\to1/H_*$. For $H_*=\infty$ it begins at an edge by Proposition~\ref{prop:three}(b). For $H_*<\infty$ it begins at an edge if $\Gamma$ is neither trivial nor infinite cyclic, by Proposition~\ref{prop:three}(e), and otherwise it can be continued to the past, by Proposition~\ref{prop:three}(c). This proves (a) and the first statement of (b).

Take a state as in Proposition~\ref{prop:null}. Then $H$ is unbounded, which completes (b). Since $n\ge2$,
\[
-\tm=\int_0^\infty\frac{\dd u}H<\infty\qquad\text{and}\qquad\int_{\tm}^0\frac{\dd t}a=\int_0^\infty\frac{e^u\,\dd u}H<\infty .
\]
With Lemma~\ref{lem:global}(b), $\log H=nu+O(\log u)$. The time since the beginning is $t-\tm=\int_u^\infty\dd u'/H(u')$, so $\log(t-\tm)=-nu+O(\log u)$, which is the statement on $a=e^{-u}$. By \eqref{eq:Hdot} and $\rho=\frac{n(n-1)}2H^2$,
\[
\frac{\dd\log H}{\dd u}=-\frac{H'}{H^2}=\frac n2\Big(1+\frac p\rho\Big).
\]
So the mean of $p/\rho$ over $[0,u]$ is $\frac2{nu}\log\frac{H(u)}{H(0)}-1$, which tends to $1$. This is (c).

If $V\ge0$, then $\tpl=\infty$ by Lemma~\ref{lem:global}(d), and $a\ge1$ for $t\ge0$ because $H>0$. So no $C^0$-extension has a future witness by Lemma~\ref{lem:future}. If $M_{\phi_0,v_0}$ begins at an edge there is no past witness either, and Lemma~\ref{lem:two} shows that there is no $C^0$-extension. This is (d).
\end{proof}

\section{Uneven universes}\label{sec:uneven}

Throughout this section $M$ is an uneven universe as in the introduction, with metric \eqref{eq:uneven}. In local coordinates $|v|_x$ denotes the norm $(v^TQ_u(x)v)^{1/2}$ at a given $u$. A curve parametrised by $u$ is timelike if and only if $|\dot x|_x<1$.

\emph{The collar.} In each proof we work on $\{u<u_0\}$ for a small $u_0$, where the bounds on $Q$ hold. Its slices $u=\text{const}$ are Cauchy hypersurfaces, since $|\dot x|$ is bounded along causal curves and $N$ is complete. If $M$ can be continued to the past, so can the collar. Indeed $u$ decreases to $u_-$ along the curve $\sigma$ of a past witness, because the slices of $M$ are Cauchy hypersurfaces, and an end piece of $\sigma$ is a past witness of the collar. So it is enough to show that the collar begins at an edge.

\emph{Comparison of norms.} Let $c|v|^2\le|v|_x^2\le C|v|^2$ with $0<c\le1\le C$, let $L$ bound the norm of the first derivatives of $Q_u$ and $\ell\ge L/(2c)$. Then
\begin{equation}\label{eq:norms}
|v|_y\le(1+\ell|y-x|)\,|v|_x ,
\end{equation}
because $|v|_y^2\le|v|_x^2+L|y-x||v|^2\le(1+\frac Lc|y-x|)|v|_x^2$. A timelike curve has $|\dot x|\le K_0:=c^{-1/2}$.

\subsection{Two closed directions}

Let $N=\R^n/\Gamma$, $u_-=-\infty$ and $\int_{-\infty}L\,\dd u<\infty$. Let $\hat M=(-\infty,u_0)\times\R^n$ and $\ell=L/(2c)$. Suppose that the collar has a past witness, and take $\mathcal W$, $A_s$, $s_0$ and $q$ from Proposition~\ref{prop:local} with $\theta=u$. The curve $s\mapsto A_s$ is a graph $x=x(u)$ over $(-\infty,u_q]$, where $u_q$ is the value of $u$ at $A_q$. So $|\dot x|_{x(u)}<1$.

\begin{lemma}\label{lem:adjust}
There are $h>0$ and $d<u_q$ with the following property. For every $b<d$ and every $\zeta\in\R^n$ with $|\zeta|\le h$ there is a future directed timelike curve from $(b,x(b)+\zeta)$ to $A_q$ that depends continuously on $\zeta$. For $\zeta=0$ it is the curve $x(u)$.
\end{lemma}

\begin{proof}
Fix any $d<u_q$. On $[b,d]$ let $\Delta$ be the solution of
\[
\dot\Delta=-\frac{\ell|\Delta|}{1+\ell|\Delta|}\,\dot x,\qquad\Delta(b)=\zeta .
\]
The curve $x+\Delta$ has velocity $\dot x/(1+\ell|\Delta|)$, whose norm at $x+\Delta$ is at most $|\dot x|_x<1$ by \eqref{eq:norms}. Moreover $|\Delta(d)|\le|\zeta|\exp\big(K_0\int_{-\infty}^d\ell\,\dd u\big)$ by Gr\"onwall's lemma. On $[d,u_q]$ let $\Delta$ go linearly to zero. There the curve $x(u)$ is uniformly timelike, by compactness. So $x+\Delta$ is timelike if $|\Delta(d)|$ is small enough, and this holds for $|\zeta|\le h$ with an $h$ that does not depend on $b$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:two}]
Suppose that the collar has a past witness. We use the notation just introduced.

\emph{A ball in the velocity ellipsoid.} Let $r=\sqrt c/C$. \emph{There is a continuous function $f_0(u)$ with $|\dot x-f_0|<r$ such that $|w-f_0|<r$ implies $|w|_{x(u)}<1$.} Let $\mathsf a=|\dot x|_x<1$. If $\mathsf a>0$ let $z=\dot x/\mathsf a$, $\nu=Qz/|Qz|$ and $f_0=\mathsf a(z-r\nu)$, and let $f_0=0$ if $\mathsf a=0$. This is continuous, and $|\dot x-f_0|=\mathsf ar<r$. If $|z+\xi-(z-r\nu)|<r$, then $2\xi\cdot\nu<-|\xi|^2/r$, and
\[
|z+\xi|_x^2=1+2\xi\cdot Qz+|\xi|_x^2<1+\Big(C-\frac{|Qz|}r\Big)|\xi|^2\le1 ,
\]
because $|Qz|\ge\sqrt c$. So the open ball of radius $r$ about $z-r\nu$ lies in the ellipsoid $\{|w|_x<1\}$. The ball of radius $r$ about $0$ does too, since $Cr^2\le1$. The ellipsoid is convex, so it contains the ball of radius $r$ about $\mathsf a(z-r\nu)+(1-\mathsf a)0=f_0$.

\emph{Choices.} Let $\gamma_1,\gamma_2$ be linearly independent translations in $\Gamma$ and $G=|\gamma_1|+|\gamma_2|$. Take $h\le1$ and $d$ from Lemma~\ref{lem:adjust}, and fix an integer $k$ with $G/(k+2)\le h/10$. For a large number $T$, chosen below depending on $h$, $k$, $G$, $c$ and $C$ only, put $M_0=4K_0T$. Then choose $[a_1,b_1]$ with $b_1-a_1=T$ so early that $b_1<d$, that the point of the curve $A_s$ at $u=a_1$ has $s\le s_0$, and that
\[
\mathsf E:=K_0M_0\int_{a_1}^{b_1}\ell\,\dd u\le\frac h{10} .
\]
For $0\le s\le1$ let $\beta_s=(1+sM_0\ell)^{-1}$. Put $f=\beta_1f_0$, $\varrho=\beta_1r$ and $S=\int_{a_1}^{b_1}\varrho\,\dd u\ge r(T-\mathsf E/K_0)$.

\emph{Two curves.} Let $\mathcal D=x(b_1)-x(a_1)-\int_{a_1}^{b_1}f\,\dd u=\int_{a_1}^{b_1}(\dot x-f)\,\dd u$. Since $\dot x-f=\beta_1(\dot x-f_0)+(1-\beta_1)\dot x$ and $1-\beta_1\le M_0\ell$, we have $|\mathcal D|\le S+\mathsf E$. So there is $\zeta\in\R^n$ with $|\zeta|\le h/2$ and $|\mathcal D+\zeta|\le S-\frac25h$. Consider curves $y$ from $x(a_1)$ to $x(b_1)+\zeta$ on $[a_1,b_1]$ with
\begin{equation}\label{eq:steer}
|\dot y-f|<\varrho .
\end{equation}
In terms of $Y(u)=y(u)-x(a_1)-\int_{a_1}^uf$ and the parameter $\varsigma=\int_{a_1}^u\varrho$ these are the curves from $0$ to $\mathcal D+\zeta$ on $[0,S]$ with speed less than one. Let $m=\frac12(\mathcal D+\zeta)$ and let $e$ be a unit vector in the direction of $m$, or any unit vector if $m=0$. As in the proof of Proposition~\ref{prop:three}(d) there is $\gamma\ne0$ in $\mathbb Z\gamma_1+\mathbb Z\gamma_2$ with $|\gamma\cdot e|\le G/(k+2)\le\frac h{10}$ and $|\gamma|\le kG$. Since $|m|\le\frac S2-\frac h5$,
\[
|m\pm\gamma|^2\le\Big(\frac S2-\frac h{10}\Big)^2+k^2G^2<\Big(\frac S2\Big)^2
\]
if $S$ is large, which we ensure by the choice of $T$. So both $m$ and $m+\gamma$ have distance less than $S/2$ from $0$ and from $\mathcal D+\zeta$. The broken straight lines through $m$ and through $m+\gamma$ at $\varsigma=S/2$ give two curves $y^{(1)},y^{(2)}$ that satisfy \eqref{eq:steer} and end at $x(b_1)+\zeta$. At the time $u_m$ with $\varsigma(u_m)=S/2$ they differ by $\gamma$.

\emph{Both lie on the same sheet.} Let $y$ be one of the two curves and $w=\dot y/\beta_1$. Then $|w-f_0|<r$, so $|w|_{x(u)}<1$. For $0\le s\le1$ define $y_s$ by
\[
y_s(a_1)=x(a_1),\qquad\dot y_s=\beta_s\big((1-s)\dot x+sw\big).
\]
Then $y_0=x$ and $y_1=y$. Since $|\dot y_s-\dot x|\le s|w-\dot x|+(1-\beta_s)|\dot x|\le2K_0s+sM_0\ell K_0$, we have $|y_s-x|\le s(2K_0T+\mathsf E)\le sM_0$ if $T\ge h/K_0$. So by \eqref{eq:norms}
\[
|\dot y_s|_{y_s}\le(1+\ell sM_0)\,\beta_s\,\big|(1-s)\dot x+sw\big|_{x}<1 ,
\]
and $y_s$ is timelike. Further
\[
\dot y_s-(1-s)\dot x-s\dot y=(\beta_s-1)(1-s)\dot x+s(\beta_s-\beta_1)w ,
\]
whose norm is at most $2s(1-s)K_0M_0\ell$. So $|y_s(b_1)-x(b_1)-s\zeta|\le \mathsf E$, and the end points of the $y_s$ have distance at most $\frac h2+\frac h{10}<h$ from $x(b_1)$. We continue $y_s$ by the curve of Lemma~\ref{lem:adjust} that starts at $(b_1,y_s(b_1))$. This gives a continuous family of future directed timelike curves from the point $(a_1,x(a_1))$ to $A_q$. For $s=0$ it is the curve $A_s$ itself, which lies in $\mathcal W$. By Proposition~\ref{prop:local}(i) all curves of the family lie in $\mathcal W$, in particular $y=y_1$.

Hence $(u_m,y^{(1)}(u_m))$ and $(u_m,y^{(2)}(u_m))$ are two different points of $\mathcal W$ with the same image in $M$. This contradicts the injectivity of $\varpi$ on $\mathcal W$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:ratios}]
Put $u=-\int_t^{t_0}\dd s/a_1$ and $\Omega=a_1$. Then $g=\Omega^2(-\dd u^2+\sum_i(a_i/a_1)^2(\dd x^i)^2)$, with $u\to-\infty$ at $\tm$. So $Q$ depends only on $u$ and $L=0$. The slices are Cauchy hypersurfaces by Lemma~\ref{lem:diag}. In the smooth structure of $(t,x)$ the function $u$ is only of class $C^3$. This is enough. The proof of Theorem~\ref{thm:two} uses that $u$ is a $C^1$ function with timelike gradient and Cauchy level sets, that timelike curves can be parametrised by $u$ and remain piecewise $C^1$, and the bounds on $Q_u$.
\end{proof}

\subsection{Near exponential expansion}

\begin{proof}[Proof of Theorem~\ref{thm:near}\textup{(a)}]
Now $N=\R^n/\Gamma$, $u_-=-\infty$, $D=-u$, $P=Q^{-1/2}$ and \eqref{eq:near} holds with an integrable function $\varepsilon(u)$. Take $u_0<0$ so that also $cI\le Q\le CI$ on the collar, and $\hat M=(-\infty,u_0)\times\R^n$. Since $|\partial_xQ|\le\varepsilon$ is integrable, Lemma~\ref{lem:adjust} applies.

\emph{Two facts.} Let $\int_{-\infty}^{b}\varepsilon\,\dd u\le \mathsf E$ and $u_1<u_2\le b$.
\begin{itemize}[nosep]
\item If $(u_1,x_1)\ll(u_2,x_2)$, then $|x_1-x_2|\le u_2-u_1+\mathsf E$, since $|\dot x|=|PP^{-1}\dot x|<\|P\|\le1+\varepsilon$.
\item If $|x_1-x_2|<u_2-u_1-\mathsf E$, then $(u_1,x_1)\ll(u_2,x_2)$. Indeed $\int_{u_1}^{u_2}(1+\varepsilon)^{-1}\dd u\ge u_2-u_1-\mathsf E$, so there is a curve along the straight segment with speed less than $(1+\varepsilon)^{-1}$, and $|\dot x|_x=|P^{-1}\dot x|<1$.
\end{itemize}

\emph{The cut.} Suppose that the collar has a past witness. Take $\mathcal W$, $A_s$, $q$, $s_0$ and $x(u)$ as before, and $h$ and $d$ from Lemma~\ref{lem:adjust}. Choose $s_1<s_0$ so small that the value $b$ of $u$ at $A_{s_1}$ satisfies $b<d$ and
\[
\mathsf E:=\int_{-\infty}^b\varepsilon\,\dd u<\frac h{1000} .
\]
Write $x_b=x(b)$, $D_b=-b$, and take $\Sigma$, $\Xi$ and $\beta$ for this $s_1$.

\emph{\textup{(A)} Let $p\in\Sigma$ and let $y$ be a future directed timelike curve in $\hat M$ from $p$ to a point $(b,x_b+\zeta)$ with $|\zeta|\le h/2$. Then $y\subset\mathcal W$.} Let $y_0$ be the curve in $\mathcal W$ from $p$ to $A_{s_1}=(b,x_b)$ given by Proposition~\ref{prop:local}(ii), and $y_1=y$. Parametrise both by $u\in[u_p,b]$ and let $c_i=Q^{1/2}(u,y_i)\,\dot y_i$, so $|c_i|<1$. For $0\le s\le1$ let $y_s$ solve
\[
\dot y_s=P(u,y_s)\,c^{(s)},\qquad c^{(s)}=(1-s)c_0+sc_1,\qquad y_s(u_p)=x_p .
\]
The right side is bounded and locally Lipschitz in $y_s$, so the solution exists on $[u_p,b]$, is unique and depends continuously on $s$. Since $|\dot y_s|_{y_s}=|c^{(s)}|<1$, $y_s$ is timelike. In $\dot y_s-(1-s)\dot y_0-s\dot y_1$ the contributions of $I$ to $P=I+(P-I)$ cancel, and the rest has norm at most $2\varepsilon$. So $|y_s(b)-x_b-s\zeta|\le2\mathsf E$, and the end points have distance at most $\frac h2+2\mathsf E<h$ from $x_b$. We continue the $y_s$ by the curves of Lemma~\ref{lem:adjust}. For $s=0$ the resulting curve lies in $\mathcal W$. By Proposition~\ref{prop:local}(i) all of them do.

\emph{\textup{(B)} No two points of $\Sigma$ are timelike related in $\hat M$.} A timelike curve from $p\in\Sigma$ to $p'\in\Sigma$, followed by a curve in $\mathcal W$ from $p'$ to $A_{s_1}$, lies in $\mathcal W$ by (A). This contradicts Proposition~\ref{prop:local}(iii).

\emph{Directions.} For an event $p=(u,x)$ with $x\ne0$ let $D_p=-u$, $r_p=|x|$, $\omega_p=x/|x|$ and $v_p=r_p-D_p$. For $p\in\Sigma$ the first fact gives $|x_p-x_b|\le D_p-D_b+\mathsf E$, so
\begin{equation}\label{eq:vup2}
v_p\le x_b\cdot\omega_p-D_b+\mathsf E .
\end{equation}
Fix $p_0\in\Sigma$. If $p\in\Sigma$ and $D_p>D_{p_0}$, then (B) and the second fact give $|x_p-x_{p_0}|\ge D_p-D_{p_0}-\mathsf E$. Hence $|v_p|\le C_1$ for all $p\in\Sigma$ with $D_p\ge D^{(1)}$, with constants $C_1$ and $D^{(1)}$.

Fix $K>\sqrt C$ and let $f=D+Kr$ and $E_R=\{f=R\}\subset\Sigma$. Since $r\le D+\text{const}$ on $\Sigma$, $D\to\infty$ uniformly on $E_R$ as $R\to\infty$. Two different points of $E_R$ with the same $\omega$ would be joined by a radial segment with speed $1/K$, and $|\dot x|_x\le\sqrt C/K<1$. This is excluded by (B). So $\omega:E_R\to S^{n-1}$ is injective for large $R$. Let $v\neq0$ be tangent to $\Sigma$ with $\dd f(v)=0$. Then $\dd D(v)=-K\dd r(v)$, and since $v$ is spacelike,
\[
K^2\,\dd r(v)^2<|\dd x(v)|_x^2\le C\big(\dd r(v)^2+r^2|\dd\omega(v)|^2\big),\qquad\text{so}\quad(K^2-C)\,\dd r(v)^2<C\,r^2|\dd\omega(v)|^2 .
\]
As in the proof of Proposition~\ref{prop:three}(b), $E_R$ is a $C^1$ hypersurface of $\Sigma$, $\omega$ is a diffeomorphism from $E_R$ onto an open set of directions, and with Proposition~\ref{prop:slice}(b), (c) for $\theta=u$
\begin{equation}\label{eq:dir2}
\beta\le\cH^{n-1}(\Xi(E_R))\le\Big(C_2\sup_{E_R}\Omega r\Big)^{n-1}\cH^{n-1}(\omega(E_R))
\end{equation}
for all large $R$, with $C_2=C_2(K,C)$. Here $\sup_{E_R}\Omega r\le(1+C_1/D)\sup_{E_R}\Omega D$.

If $\sup_xD\Omega\to0$, the right side of \eqref{eq:dir2} tends to zero, a contradiction. This proves the first case of (a).

\emph{At least two closed directions.} Let $D\Omega$ be bounded near the past end and $\Gamma$ neither trivial nor infinite cyclic. By \eqref{eq:dir2}, $\cH^{n-1}(\omega(E_R))\ge c_2>0$ for large $R$. We use the subgroup $\Gamma_0$ and $A_\gamma$, $u_\gamma$ from the proof of Proposition~\ref{prop:three}(e). The vectors $u_\gamma$ form a lattice in a subspace of dimension $m\ge2$ on which every $A_\gamma$ is the identity, and we choose the origin of $\R^n$ accordingly from the start. Let $\varsigma=h/16$, and for $\xi\in\omega(E_R)$ let $p(\xi)\in E_R$ be the point with $\omega_p=\xi$. Put
\[
G_R=\big\{(\xi,z):\ \xi\in\omega(E_R),\ v_{p(\xi)}+\varsigma<z<v_{p(\xi)}+2\varsigma\big\}\subset S^{n-1}\times\R .
\]
Its volume is at least $\varsigma c_2$ and $|z|\le C_1+2\varsigma$ on it. As in that proof, the action $\gamma(\xi,z)=(A_\gamma\xi,z+u_\gamma\cdot\xi)$ preserves the volume, and the number of $\gamma\in\Gamma_0$ with $|u_\gamma|\le k$ grows like $k^m$, while the translates of $G_R$ lie in a set whose volume grows linearly in $k$. So there is a $k$, independent of $R$, such that for every large $R$ there are $\gamma\in\Gamma_0$, $\gamma\ne\mathrm{id}$, with $|u_\gamma|\le2k$, and $(\xi,z)\in G_R$ with $(\xi',z')=(A_\gamma\xi,z+u_\gamma\cdot\xi)\in G_R$.

Let $D_*>D_b$ be large, and consider the event $q_*=(-D_*,(D_*+z)\xi)$ and its image $\gamma q_*=(-D_*,(D_*+z)\xi'+u_\gamma)$. Let $p=p(\xi)$ and $p'=p(\xi')$. Recall that $u_\gamma\cdot\xi'=u_\gamma\cdot\xi$ and $|\lambda\xi+w|\le\lambda+w\cdot\xi+\frac{|w|^2}{2\lambda}$ for $\lambda\ge|w|$.
\begin{itemize}[nosep]
\item By \eqref{eq:vup2} the distances of $q_*$ and of $\gamma q_*$ from $x_b$ are at most $D_*+z-x_b\cdot\xi+O(1/D_*)$ and $D_*+z'-x_b\cdot\xi'+O(1/D_*)$, and both are at most $D_*-D_b+\mathsf E+2\varsigma+O(1/D_*)$. Since $2\mathsf E+2\varsigma<\frac h4$, for large $D_*$ there are points at distance less than $\frac h2$ from $x_b$ whose distance from $q_*$, or from $\gamma q_*$, is less than $D_*-D_b-\mathsf E$. By the second fact $q_*$ and $\gamma q_*$ can be joined to such points at $u=b$.
\item $p\ll q_*$, because for large $R$ the distance of the two positions is $r_p-D_*-z=D_p-D_*+v_p-z<D_p-D_*-\varsigma$, and $\varsigma>\mathsf E$.
\item $p'\ll\gamma q_*$, because the distance of the positions is at most $r_{p'}-D_*-z-u_\gamma\cdot\xi'+\frac{2k^2}{r_{p'}-D_*-z}=D_{p'}-D_*+v_{p'}-z'+o(1)$ as $R\to\infty$, which is less than $D_{p'}-D_*-\mathsf E$ for large $R$.
\end{itemize}
Here $D_*$ is chosen first, independently of $R$, and then $R$. So $q_*$ and $\gamma q_*$ lie on curves to which (A) applies, and both lie in $\mathcal W$. They are different, because $\Gamma$ acts freely, and they have the same image in $M$. This contradicts the injectivity of $\varpi$ on $\mathcal W$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:near}\textup{(b)}]
We adapt the proof of Proposition~\ref{prop:three}(c). Put $\lambda=1/D=-1/u$, $v=r-D$ and $\omega=x/r$, for $v$ in a bounded open interval $J$ and $\omega$ in the cap $\{\omega\cdot e_1>\cos\alpha\}$. For small $\lambda>0$ these are smooth coordinates on an open subset of $\hat M$. If $\Gamma$ is infinite cyclic we take the axis of its generator as the first coordinate axis and $J$ shorter than the translation length times $\cos\alpha$. As shown there, the open subset is then mapped injectively to $M$. From $\dd u=\dd\lambda/\lambda^2$ and $\dd r=\dd v-\dd\lambda/\lambda^2$,
\[
\Omega^2(-\dd u^2+|\dd x|^2)=\Omega^2\dd v^2-2\,\Omega^2D^2\,\dd\lambda\,\dd v+\Omega^2(D+v)^2\,\dd\omega^2 .
\]
As $\lambda\to0$ this converges uniformly to $-2\kappa^2\,\dd\lambda\,\dd v+\kappa^2\dd\omega^2$. The remaining part $\Omega^2(Q-I)(\dd x,\dd x)$ with $\dd x=\omega\,\dd v-D^2\omega\,\dd\lambda+r\,\dd\omega$ has coefficients bounded by a constant times $\Omega^2D^4\|Q-I\|$, which tends to $\kappa^2\lim D^2\|Q-I\|=0$. So the metric extends continuously by $-2\kappa^2\,\dd\lambda\,\dd v+\kappa^2\dd\omega^2$ to $\lambda\le0$, and this is a Lorentzian metric. The gluing, its Hausdorff property and the past witness $\lambda=s$, $v=v_0+s$, $\omega=\omega_0$ are as in the proof of Proposition~\ref{prop:three}(c).
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:stretch}]
Let $D$, $H_*$ and so on belong to the flat universe $(M,g)$. If $D_\infty<\infty$, then $H$ is unbounded by Lemma~\ref{lem:aD}, and Proposition~\ref{prop:five} applies to $w^2g$. Let $D_\infty=\infty$. Then $aD\to1/H_*$ by Lemma~\ref{lem:aD}, and $w^2g=\Omega^2(-\dd u^2+|\dd x|^2)$ with $u=-D$ and $\Omega=wa$. Since $w\to w_0$ uniformly, $D\Omega\to w_0/H_*$ uniformly. So for $H_*=\infty$, and for $H_*<\infty$ if $\Gamma$ is neither trivial nor infinite cyclic, $(M,w^2g)$ begins at an edge by Theorem~\ref{thm:near}(a) with $Q=I$. If $H_*<\infty$ and $\Gamma$ is trivial or infinite cyclic, multiply the metric \eqref{eq:null} by $w^2$. In the coordinates used there it converges to $w_0^2(-2\,\dd L\,\dd v+\kappa^2\dd\omega^2)$, and the extension is constructed as before. As in Corollary~\ref{cor:ratios} it does no harm that $u$ is only of class $C^3$. The proof of Theorem~\ref{thm:near}(a) uses in addition only that $D+K|x|$ is a $C^1$ function on $\Sigma$.
\end{proof}

\subsection{Finite conformal past}

\begin{lemma}\label{lem:short}
Let $u_-=0$ and let $N$ be compact or $N=\R^n/\Gamma$ with the flat background metric. In the first case let $\hat N=N$, in the second $\hat N=\R^n$. If \eqref{eq:LM} holds, then timelike curves can be deformed in $(0,b_0)\times\hat N$ for all sufficiently small $b_0>0$.
\end{lemma}

\begin{proof}
\emph{Reduction to coordinates.} If $N$ is compact, there are finitely many charts of $N$ whose images contain the closed ball $\overline{B_3}\subset\R^n$ such that the preimages of $B_1$ cover $N$. In these charts $cI\le Q_u\le CI$ on $B_3$ with constants $0<c\le1\le C$. The first and second partial derivatives of $Q_u$ are bounded by a constant times $L+1$ and $L_2+L+1$, and \eqref{eq:LM} holds for these bounds as well. If $K_0b_0<1$, then every timelike curve in $(0,b_0)\times N$ that starts over the preimage of $B_1$ stays over that of $B_2$. So we may work in $B_3$, with $L$ and $L_2$ as bounds for the partial derivatives. For $\hat N=\R^n$ we work in $\R^n$.

\emph{The family.} Let $x_0,x_1:[a_1,b_1]\to B_2$ (or $\R^n$) be the spatial parts of two timelike curves with the same end points, $0<a_1<b_1<b_0$. Let $v_i=\dot x_i$, $e(u)=|v_1-v_0|^2$ and $I=\int e\,\dd u$. If $I=0$ the curves agree. Let $I>0$. For $s\in[0,1]$ put $\mu=s(1-s)$, $x_s=(1-s)x_0+sx_1$ and $w_s=\dot x_s$. We have $|x_1-x_0|^2\le uI$ and $|w_s|\le K_0$. The function $\mathsf G(s)=|w_s|_{x_s}^2$ satisfies
\[
\mathsf G''\ge2ce-4K_0L\,|x_1-x_0|\sqrt e-K_0^2L_2\,|x_1-x_0|^2\ge ce-C_1(L_2+L^2)\,uI ,
\]
with $C_1=4/c^2$. Since $\mathsf G(0),\mathsf G(1)<1$ and $\sqrt z\le\frac12(1+z)$,
\begin{equation}\label{eq:ws}
|w_s|_{x_s}\le1-\tfrac14c\mu e+\tfrac14C_1\mu I\,u(L_2+L^2).
\end{equation}
Let $\ell=1+L/(2c)$ and
\[
\varrho=\frac{1-\frac14c\mu e}{1+\mu I\ell}>0,\qquad z_s=w_s\min\Big(1,\frac{\varrho}{|w_s|_{x_s}}\Big).
\]
Here $\varrho>0$, because $\mu\le\frac14$ and $e\le4K_0^2=4/c$. So $z_s$ is $w_s$ cut off at the norm $\varrho$, with $z_s=0$ where $w_s=0$. From \eqref{eq:ws} and $(1+\mu I\ell)^{-1}\ge1-\mu I\ell$ we get
\[
|w_s-z_s|\le\mu I\,\chi(u),\qquad\chi=K_0\big(\tfrac14C_1u(L_2+L^2)+\ell\big),\qquad\mathsf J:=\int_0^{b_0}\chi\,\dd u<\infty .
\]
Let $\mathsf A_s=\int_{a_1}^{b_1}(w_s-z_s)\,\dd u$, so $|\mathsf A_s|\le\mu I\mathsf J$, and define
\[
y_s(a_1)=x_0(a_1),\qquad\dot y_s=z_s+\frac eI\,\mathsf A_s .
\]
Then $y_s(b_1)=x_s(b_1)$ is the common end point, and $|y_s-x_s|\le2\mu I\mathsf J$.

\emph{These curves are timelike if $b_0$ is small.} $\mathsf J\to0$ as $b_0\to0$. Let $2\mathsf J<1$ and $\sqrt C\,\mathsf J<\frac c4$. Since $I\le4b_0/c$, the $y_s$ stay in $B_3$ for small $b_0$. Let $0<s<1$. By \eqref{eq:norms} and $|y_s-x_s|<\mu I$,
\[
|z_s|_{y_s}<(1+\mu I\ell)\varrho=1-\tfrac14c\mu e ,
\]
and $|\frac eI\mathsf A_s|_{y_s}\le\sqrt C\,\mu e\,\mathsf J\le\frac14c\mu e$. So $|\dot y_s|_{y_s}<1$. For $s\in\{0,1\}$ we have $\mu=0$ and $\varrho=1$, so $z_s=w_s$, $\mathsf A_s=0$ and $y_s=x_s$. The velocities are piecewise continuous in $u$ with one-sided limits, for which the same estimates hold. They are bounded and depend continuously on $s$ for fixed $u$, so $y_s(u)$ is continuous in $(s,u)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:finite}]
We may assume $u_-=0$. Take $b_0<u_0$ as in Lemma~\ref{lem:short} and suppose that the collar $(0,b_0)\times N$ has a past witness. Proposition~\ref{prop:slice} applies with $\theta=u$ and $\hat M=(0,b_0)\times\hat N$. Let
\[
\tau(u)=-\int_u^{b_0/2}\mathsf F(s)^{1-n}\,\dd s ,
\]
which tends to $-\infty$ as $u\to0$ by \eqref{eq:F}. This is a $C^1$ function with timelike gradient. In local coordinates $\nabla\tau=-\Omega^{-2}\mathsf F^{1-n}\partial_u$ and $\vol_g=\Omega^{n+1}\sqrt{\det Q_u}\,|\dd u\,\dd x|$, so
\[
|\iota_{\nabla\tau}\vol_g|=\Big(\frac\Omega{\mathsf F}\Big)^{n-1}\sqrt{\det Q_u}\,|\dd x|\le C'\,|\dd x| .
\]
The projection of $\Sigma$ to $\hat N$ along the lines $x=\text{const}$ is a local diffeomorphism, because these lines are timelike. It is injective, because $\Sigma$ contains no two timelike related points. Its image is relatively compact, since $\Sigma\subset J^-(\hat T)$, $u$ is bounded and the speeds are bounded. So the integral of $|\iota_{\nabla\tau}\vol_g|$ over $\Sigma$ is finite, against Lemma~\ref{lem:area}.
\end{proof}

\section{Remarks}\label{sec:remarks}

\begin{remark}[One space dimension]
For $n=1$ and $a=t$, condition \eqref{eq:energy} holds and $H=1/t$ is unbounded. But on $(0,\infty)\times\R$ the metric $-\dd t^2+t^2\dd x^2$ is that of a wedge in two-dimensional Minkowski space, so the spacetime can be continued to the past. Hence $n\ge2$ is needed in Theorem~\ref{thm:main}. More generally, if $n=1$, $a\to0$ and $\int_{\tm}a\,\dd t<\infty$, in particular if $\tm>-\infty$, then the spacetime can be continued to the past. Take $b$, $L$ and $D_b$ as in the proof of Proposition~\ref{prop:three}(c) and $v=x-D_b$. Then $g$ is given by the first three terms of \eqref{eq:null}, which converge to $-2\,\dd L\,\dd v$ as $L\to0$. See \cite[Section~3.2]{GL} and \cite[Section~1.2]{S23}.
\end{remark}

\begin{remark}[The conditions in Theorem~\ref{thm:harm}]
Condition (iii) cannot be dropped. In the flat slicing of de Sitter space, $a=e^t$, the function $\tau=-e^{-nt}/n$ satisfies $\Box\tau=0$ and $\tau\to-\infty$, and (ii) holds by Lemma~\ref{lem:diag}. But the spacetime can be continued. The flux in (iii) is infinite, because $\int_{-\infty}\dd t/a=\infty$ and the past of a point meets every line $x=\text{const}$.

Condition (ii) cannot be dropped either. The Taub region between the two horizons of the Taub--NUT spacetime has compact spatial slices $S^3$ and a metric $-\dd t^2+a^2(\xi_1^2+\xi_2^2)+b^2\xi_3^2$ with left-invariant one-forms $\xi_i$. At the past end $a$ has a positive limit and $b$ vanishes to first order in $t$. So $\tau=-\int_t^{t_0}\dd s/(a^2b)$ tends to $-\infty$ with $\Box\tau=0$, and (iii) holds since the slices are compact. But the spacetime has smooth extensions through this end \cite[Section~5]{CR}. So (ii) fails. Near this end timelike curves can wind around the fibres of $S^3\to S^2$, and curves with the same end points that wind differently need not be deformable into each other through timelike curves, although $S^3$ is simply connected.
\end{remark}

\begin{remark}[Massless scalar fields]
In a solution of the Einstein equations with a massless scalar field $\phi$ whose gradient is timelike, $\phi$ itself satisfies $\Box\phi=0$. If $\phi$ or $-\phi$ tends to $-\infty$ at the Big Bang and its level sets are Cauchy hypersurfaces, it can serve as $\tau$. No symmetry is needed, and only (ii) and (iii) remain to be checked. We do not check them here for the perturbed Big Bangs in the literature. Those with the asymptotics required in \cite{P3} are treated there by other means.
\end{remark}

\begin{remark}[Matter with unbounded $p/\rho$]
For $p\le\rho$ and $\int\dd t/a<\infty$ the flux argument gives a second proof of Theorem~\ref{thm:main}, by Proposition~\ref{prop:three}(a), since then $a^nH$ is nondecreasing and $\int\dd t/a^n=\infty$. For $a=t^q$ with $0<q<1/n$ this integral is finite, and we need Proposition~\ref{prop:five}. For these powers and $N=\R^n$ see also \cite[Theorem~1.3]{P1}. We do not know whether the upper bound $p\le C\rho$ can be dropped. It fails, for instance, for $a=1/\log(1/u)$ in terms of conformal time $u>0$, where $p/\rho$ is unbounded as $u\to0$. In this example the integral $\int\dd t/a^n$ is finite for $n\ge2$.
\end{remark}

\begin{remark}[Our universe]
In the standard cosmological model with flat slices, matter, radiation and a cosmological constant, $H$ is unbounded and $-\rho\le p\le\rho$. So this model, continued back with its own equations, begins at an edge. Inflation replaces its earliest part. Suppose that homogeneous scalar fields with a $C^2$ potential that is bounded below govern the whole past of that phase. By Theorem~\ref{thm:sf} the edge then disappears only if space is infinite with trivial or cyclic fundamental group, and only for special initial states. Whether space is finite is not known. The real universe is not exactly homogeneous, and Section~\ref{sec:not} lists what our results on uneven universes leave open. General relativity is not expected to hold at the highest densities, and we do not know which model describes the earliest times.
\end{remark}

\end{document}